%% file: curvature.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\usepackage{txfonts}
\usepackage{microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Pressure curvature for quasi-Bernoulli measures and fluctuations under overlaps},pdfauthor={Mark Gladden - Astra 6.3}}
\definecolor{ink}{HTML}{1E4968}
\definecolor{aqua}{HTML}{007568}
\definecolor{rust}{HTML}{A24414}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\rev}{rev}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\1}{\mathbf 1}
\newcommand{\sH}{\mathcal H}
\newcommand{\sP}{\mathcal P}
\newcommand{\iid}{\mathrm{ind}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\mathrm d}
\title{Pressure curvature for quasi-Bernoulli measures\\and fluctuations under overlaps}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a finite-alphabet quasi-Bernoulli law and a word function with bounded concatenation defect, we prove that the pressure has a classical second derivative at every real tilt. It equals the limiting variance per letter under the tilted law. It is strictly positive unless the function is linear in word length up to a uniformly bounded error. For information this answers the question of Bhouri and Heurteaux about curvature at one. The key step rules out oscillation of the variance per letter without any prescribed rate of mixing. We average over path lengths, identify an infinite invariant measure on each side of an exponentially weighted maximum and separate the two sides by a short gap. For projections through overlapping similarities, bounded packing of distinct stopped maps and a dimension deficit give a normal limit at the actual standard deviation and a pressure normalization for the iterated logarithm law. Independent letters allow a Brownian approximation and a quadratic pressure expansion even under growing packing bounds.
\end{abstract}

\section{Pressure and information}\label{sec:main}

How much can the information in a long word fluctuate when the probability of every concatenation is comparable to the product of its two probabilities? Bhouri and Heurteaux \cite[Remark~4.3 and \S4.3]{BH} ask whether the $L^q$-spectrum of a quasi-Bernoulli measure has a second derivative at $q=1$ and when that derivative is strictly positive. In their sign convention the negative first derivative gives the dimension. Strict convexity alone would allow zero curvature at a specified point. We obtain a variance formula at every point, including the precise exception to positivity at one.

Write $[w]$ for a cylinder in the full one-sided shift on a finite alphabet $\mathcal A$, $T$ for the left shift and $\mu[w]$ for $\mu([w])$. A probability $\mu$ is quasi-Bernoulli if
\begin{equation}\label{eq:qb}
 C^{-1}\mu[u]\mu[w]\le \mu[uw]\le C\mu[u]\mu[w]
 \qquad\text{for all finite words }u,w .
\end{equation}
Discard zero-mass letters, which by \eqref{eq:qb} occur with probability zero at every site. Every remaining word then has positive mass. Stationarity is optional unless explicitly required. Let $f$ be real on the finite words, zero on the empty word, with
\begin{equation}\label{eq:def}
 |f(uw)-f(u)-f(w)|\le B.
\end{equation}
All logarithms are natural. Set $f_n(x)=f(x_1\cdots x_n)$ and
\[
 K(\theta)=\lim_{n\to\infty}\frac1n\log\E_\mu e^{\theta f_n}.
\]
A stationary tilted law $p_\theta$ is specified by the uniform cylinder comparison
\begin{equation}\label{eq:tilt}
 p_\theta[w]\asymp_\theta\mu[w]\exp\{\theta f(w)-|w|K(\theta)\}.
\end{equation}
Here $\asymp$ means two positive constant bounds on the ratio. We use $\lesssim$ for the upper bound alone.

\begin{theorem}[Pressure curvature]\label{th:symbol}
Under \eqref{eq:qb}--\eqref{eq:def}, $K$ is finite and twice differentiable on $\R$. For every $\theta$ the stationary law \eqref{eq:tilt} exists, is unique and satisfies
\begin{equation}\label{eq:v}
 K''(\theta)=v_\theta=\lim_{n\to\infty}\frac{\Var_{p_\theta} f_n}{n}.
\end{equation}
At $\theta=0$ the limit also holds under $\mu$. If $f(w)=a|w|+O(1)$ uniformly in $w$ for some $a$, then $K(\theta)=a\theta$. Otherwise $0<\inf_I v_\theta\le\sup_I v_\theta<\infty$ on each compact interval $I$ of tilts.

In the latter case put $X_n=f_n-nK'(\theta)$. Under $p_\theta$, and also under $\mu$ at zero tilt,
\[
 \frac{X_n}{\sqrt{nv_\theta}}\ \Longrightarrow\ \mathcal N(0,1),
 \qquad
 \limsup_{n\to\infty}\frac{\pm X_n}{\sqrt{2v_\theta n\log\log n}}=1
 \quad\text{almost surely for each sign}.
\]
The normal limit holds with convergence of exponential moments at every fixed real argument.
\end{theorem}

In particular $K'$ is locally Lipschitz, and $K$ is locally strongly convex in the second case, by the mean value theorem. We make no continuity assertion for $K''$.

\begin{corollary}[The question at one]\label{co:information}
For an $\ell$-adic quasi-Bernoulli measure $m$ on $[0,1)^d$ in the sense of \cite[(4.1)]{BH}, let $g$ be the number of positive first-level cubes, $I_n(x)$ the negative log mass of the level-$n$ cube containing $x$, and
\[
 \tau(q)=\lim_n\frac{\log\sum_{Q}m(Q)^q}{n\log\ell}
\]
with the sum over positive level-$n$ cubes. Then $\tau$ is twice differentiable on $\R$ and
\[
 \tau''(1)=\lim_n\frac{\Var_m I_n}{n\log\ell}.
\]
This quantity is strictly positive exactly when $D=-\tau'(1)<\delta=\log g/\log\ell$. Here $D$ is the almost sure local dimension and $\delta$ the support dimension. At equality $m$ is comparable to the homogeneous measure on its support.
\end{corollary}

In the half-open grid the canonical digits exclude tails of repeated $\ell-1$ in any coordinate, since the corresponding nested half-open intervals have empty intersection. The canonical digit law satisfies \eqref{eq:qb} and information $f(w)=-\log\mu[w]$ satisfies \eqref{eq:def} with $B=\log C$. Thus $\tau(q)=K(1-q)/\log\ell$ and $K(1)=\log g$. In the bounded case, summing the mass bounds over words forces $a=\log g$ and gives comparison with the uniform digit law. In the other case $K'(0)<K(1)$ by Theorem~\ref{th:symbol}. The dimension and ball statements are proved in Section~\ref{sec:grid}.

\subsection{What the variance limit adds}

The tilted measures and first derivatives are part of the established theory of almost additive potentials. Apply Barral and Feng \cite[Theorems~1.2--1.3]{BF} with identity factor, weights $(1,0)$ and the two cylinder potentials $\log\mu[w]$ and $f(w)$. Even strict convexity outside the bounded case follows from their results. An optimizer at an interior point of an affine segment optimizes at both ends by the variational principle. Dividing its two Gibbs estimates gives $f(w)=a|w|+O(1)$. For information, the bounded partition error and first-order dimension theory appear in \cite[\S4]{BH}. Their Theorem~4.1 bounds the two signed limsups from above assuming a quadratic expansion. Theorem~4.7 gives unbounded excursions on the square-root scale under a positive quadratic coefficient. Their Theorems~4.10 and 4.12 use doubling of the respective pressure remainders, and Corollary~4.14 assumes analyticity for a Hausdorff and packing measure dichotomy. Here both signed limsups are exact in the nondegenerate case and the quadratic coefficient follows from \eqref{eq:qb}.

For additive observables in a function space with a spectral gap, the identity of the pressure Hessian with asymptotic variance is classical. See, for example, Giulietti et al.\ \cite[Theorem~D and \S2.1, (H3)--(H4)]{GKLM}. The distinction between the hypotheses matters even for explicit examples. B\'ar\'any, K\"aenm\"aki and Morris \cite[Example~2.10(2)]{BKM} give a quasi-Bernoulli equilibrium state of a planar matrix cocycle which is Gibbs for no H\"older potential.

For a Bowen observable whose $n$-step sums have uniformly bounded oscillation on $n$-cylinders, choose one representative sum per cylinder. Splitting a sum gives \eqref{eq:def} with twice the oscillation bound. The true sums differ by $O(1)$, so the pressure, variance limit and fluctuation results agree. This covers the central limit question for non-Markov potentials on a finite full shift discussed by Carrasco and Rodr\'iguez-Hertz \cite[\S9, especially Theorem~9.3 and Remark~9.28]{CRH} for such observables under \eqref{eq:qb}. Their martingale construction uses finite memory of the driving potential. We do not address general subshifts or flows.

Cuneo \cite[Theorem~1.2]{Cuneo} gives continuous additive representatives with sublinear error. The stronger measurable representation in Cantrell et al.\ \cite[Theorem~3.6]{CCCR} gives bounded error for a fixed invariant measure. Its increments can depend on the infinite future, so cylinder mixing estimates need not apply to them.

For centered bounded local observables of a stationary source, relative mixing implies maximal correlation tends to zero. Indeed the relative error bounds the covariance of two separated tests by that error times the product of their $L^1$ norms. For diverging variance, Ibragimov's theorem, as stated in \cite[Theorem~1.1]{Matsui}, then gives a normal limit and variance of the form $n$ times a slowly varying function. For information variance, compare the limsup definition and the finite-state Markov result of Kontoyiannis and Verd\'u \cite[(108), Theorem~12]{KV}, and the quantitative mixing conditions in Haydn \cite[Theorem~2 and Proposition~10]{Haydn}. Appendix~\ref{sec:mixing} exhibits an eight-letter source satisfying \eqref{eq:qb} without dyadically summable maximal correlations.

To see the obstruction, fix a stationary law $p$ satisfying \eqref{eq:qb} in the nondegenerate case. Put $a=\lim_n\E_p f_n/n$, $X_k=f_k-ka$ and $\sigma_n^2=\Var_p f_n$. Approximate independence of adjacent large blocks yields $\sigma_{\lfloor cn\rfloor}^2/\sigma_n^2\to c$, and a record argument gives $\sigma_n^2\asymp n$. These facts leave room for a bounded, slowly varying factor without a limit. To remove it we give the $k$th split of a path of length $N$ weight
\[
 \frac{e^{tX_k}}{\sum_{i=0}^N e^{tX_i}},\qquad t>0 .
\]
The sum over all splits and all lengths through $n$ equals $n+1$. Reading outwards from a split produces two path measures, each of size $\sigma_n$ after exponential weighting. The nonlinear function of the two halves in the denominator requires their joint distribution. Section~\ref{sec:half} identifies a limiting measure on each side. In Section~\ref{sec:split} we delete a fixed gap to compare the true sum to an independent product of size $D_t\sigma_n^2$. The multiplicative error can be made arbitrarily small. The same $D_t>0$ works along every subsequence and cancels in the comparison of upper and lower limits. Section~\ref{sec:pressure} finishes the pressure argument. The iterated logarithm proof in Section~\ref{sec:lil} also treats a geometric clock.

\subsection{Scope under projection}

For a projection with overlaps, information about a map can differ greatly from information about a word that represents it. Sections~\ref{sec:geo}--\ref{sec:examples} distinguish two results. With dependent codes and bounded packing of distinct maps we prove a central limit theorem and an exact pressure normalization of the iterated logarithm law (Theorem~\ref{th:dep}). The variance per unit time converges in the injective stopped-word case. In general the error of joining two map observations can have an exponential tail and still be unbounded on particular words. Section~\ref{sec:examples} gives such an example and explains why the proof of Theorem~\ref{th:symbol} stops there. With independent letters we obtain a second-order expansion and a strong approximation under a range of packing bounds (Theorem~\ref{th:iid}). The packing condition counts maps even when many words represent one map. It does not impose \eqref{eq:qb} on the projected grid.

\section{Records and normalized blocks}\label{sec:pre}

\subsection{Stationarity and separation at a cut}

Summing \eqref{eq:qb} over prefixes shows that every shift of $\mu$ is comparable to $\mu$ with the same constant. A weak limit of Ces\`aro averages is stationary, still comparable on cylinders and hence on Borel sets, and satisfies \eqref{eq:qb} with a possibly larger constant. In the next three sections let $p$ be a stationary law satisfying \eqref{eq:qb}, using $C$ for its constant.

For $g$ omitted symbols let $\psi(g)$ be the supremum of
$|p(U,V)/(p(U)p(V))-1|$ over positive events in two finite blocks separated by that gap. We have $\psi(g)\to0$ by Bradley \cite[Theorem~4.1(2)]{Bradley}. Indeed on the two-sided stationary extension the upper and lower adjacent ratios are bounded by $C$ and $C^{-1}$ by approximation. Here is a direct verification. First, $p$ is ergodic since approximating an invariant event and its complement by finite events, separating by a shift and using the lower cut bound forces one of their probabilities to vanish. The same applies to $p\otimes p$ on the paired alphabet.

Let $m,M$ be the infimum and supremum of adjacent word ratios. For outer words $U,V$ with gap $g$ write $R=p(U,V)/(p[U]p[V])$. Place fixed adjacent words $a,b$ at each possible position $j$ inside the gap. By cutting between them,
\[
 m\,p(U,a_j)p(b_j,V)\le p(U,a_j,b_j,V)\le M\,p(U,a_j)p(b_j,V).
\]
Average over $j$ and divide by $p[U]p[V]$. The middle becomes $R(p[ab]+o(1))$ uniformly in the outer words. Indeed the conditional gap law is dominated by $C^3$ times its unconditioned law by two cuts and the lower outer bound, so $L^1$ convergence of empirical frequencies applies. The product without its constant becomes $p[a]p[b]+o(1)$ by the same argument on two independent gap copies, conditional respectively on $U$ and on $V$, with domination $C^2$. Take inner ratios arbitrarily close to $M$ for the upper estimate on $R$ and to $m$ for the lower. Thus $R\to1$ uniformly, and summation gives the event assertion.

\begin{lemma}[Tests after a stop]\label{le:stop}
Let $\tau$ be an almost surely finite prefix stopping time, $A$ integrable and determined by the stopped prefix, and $G$ a centered integrable test on the future. Then
\begin{equation}\label{eq:stop}
 |\E[A(G\circ T^\tau)]|
 \le \E|A|\big(C\norm{G-G\circ T^g}_1+\psi(g)\norm{G}_1\big).
\end{equation}
In particular the left side is $o(1)$ uniformly for $\E|A|\le1$ if $\norm G_1$ stays bounded and $\norm{G-G\circ T}_1\to0$.
\end{lemma}
\begin{proof}
On each stopped cylinder the conditional future law is dominated by $Cp$, so the first term pays for moving the test $g$ steps. Relative mixing bounds the shifted conditional expectation by $\psi(g)\norm G_1$, by integration of positive and negative parts. Sum over cylinders. For the limit use telescoping at fixed $g$, then send $g$ to infinity.
\end{proof}

\subsection{The size of the maximum}

Under $p$, the sequence $\E f_n$ is additive up to $B$ by stationarity. Thus $a=\lim_n\E f_n/n$ exists and $|\E f_n-na|\le B$, by subadditivity after adding $B$ and superadditivity after subtracting it. Write
\[
 X(w)=f(w)-a|w|,\quad S_j=X(x_1\cdots x_j),\quad
 M_n=\max_{0\le j\le n}S_j,\quad J=B+\max_{i\in\mathcal A}|X(i)|.
\]
We have $S_0=0$ and increments bounded by $J$. Assume from now through Section~\ref{sec:split} that $X$ is unbounded in absolute value. It takes arbitrarily large values of both signs. In fact if $X\le L$ with $L\ge0$ and $X(v)<-L-2B-1$, look for $v$ in a disjoint grid of $|v|$-slots. With $k$ occurrences, splitting around them gives $S_n\le(k+1)L+kX(v)+2kB\le L-k$. This contradicts $|\E S_n|\le B$ since $\E k=\lfloor n/|v|\rfloor p[v]$. Apply the argument also to $-X$.

The connection of persistence with expected maxima has precedents for stationary increments \cite[Theorems~2 and 4]{AGPP} and reversed Markov sums \cite[Theorems~1 and 2]{LS}. For bounded defect we need a two-sided estimate, obtained by inserting two fixed words.

\begin{lemma}[Record convolution]\label{le:records}
Let $a_k$ be the probability that every suffix of a $k$-word has $X\ge-B$ and $b_k$ the probability that every prefix has $X\le B$, with $a_0=b_0=1$. Then
\[
 \sum_{k=0}^N a_k b_{N-k}\asymp1,\qquad
 \sum_{k=0}^n a_k\asymp \sum_{k=0}^n b_k\asymp 1+\E M_n\asymp\sqrt{n+1}.
\]
\end{lemma}
\begin{proof}
A maximizing index in a word of length $N$ gives a split satisfying both restrictions by \eqref{eq:def}. A union bound and \eqref{eq:qb} give the lower convolution bound $1/C$. Choose words $u,v$ of lengths $d,e$ with $X(u)>3B+1$ and $X(v)<-3B-1$. Between any qualifying left and right words insert $uv$. At the left endpoint $k$ we have $M_k\le S_k+2B$, so $S_{k+d}>M_k+1$. Every prefix ending at or after $k+d+e$ has value at most $S_{k+d}+X(v)+3B<S_{k+d}-1$. The first global maximizer therefore lies strictly inside the inserted interval. There are at most $d+e$ possible $k$ for each augmented word, including in case of ties. The summed pattern probabilities are at least $C^{-3}p[u]p[v]\sum_k a_kb_{N-k}$. This proves the upper bound.

Positive record increments require the suffix condition and are at most $J$. Conversely appending $u$ after any qualifying prefix raises the maximum by more than one. Thus
\[
 \E M_n\le J\sum_{k\le n}a_k,\qquad
 \frac{p[u]}C\sum_{k\le n}a_k\le\sum_{k\le n}\E(M_{k+d}-M_k)\le d\E M_{n+d}.
\]
For $b_k$ use the reversed law $p^R[w]=p[\rev w]$ and $-X(\rev w)$. Its maximum differs from $M_n-S_n$ by at most $B$ on the original word. Hence both sums are comparable to $1+\E M_n$, using the bounded increments. Their product is comparable to $n+1$ by summing the convolution through $n$ and $2n$ for the two bounds.
\end{proof}

\begin{lemma}\label{le:linear}
For all sufficiently large $n$, $\sigma_n^2=\Var_p S_n\asymp n$. For some $c>0$,
$\sup_{n\ge1}\E\exp(c\max_{j\le n}|S_j|/\sqrt n)<\infty$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{le:records} to both signs to get $\E\max_{j\le n}|S_j|\le L\sqrt n$. Put $r=J+B+2CL\sqrt n$. After first reaching absolute height $ir$ or more, $i\ge1$, reaching $(i+1)r$ requires an absolute maximum at least $r-J-B$ in the remaining word. The conditional probability is at most $1/2$ by \eqref{eq:qb} and Markov's inequality. Iteration gives the exponential bound.

Write $e_n=\E|S_n|$. For $m\le n$, compare independent words of lengths $m,n-m$ using the lower cut bound and Jensen's inequality to get
$Ce_n\ge \E_\iid|S_m+S'_{n-m}|-B\ge e_m-2B$.
Put $H=2(Ce_n+2B)+1$. At a first crossing of height $t>0$ a fresh word of the remaining length has value at least $-H$ with probability at least $1/2$ by the bound on $e_m$. The lower cut estimate gives conditional probability at least $1/(2C)$ for the actual remainder. Hence $p(M_n\ge t)\le2C p(S_n\ge t-H-B)$. Integrating gives $\E M_n\le2C(e_n+H+B)$ and forces $e_n\gtrsim\sqrt n$ eventually. Now $\sigma_n^2\ge e_n^2-B^2$.
\end{proof}

\subsection{Gaussian limits before variance convergence}\label{sec:gauss}

Omit the finitely many indices with zero variance whenever dividing by $\sigma_n$. Write $Y_n=(S_n-\E S_n)/\sigma_n$. A one-step shift changes it by at most $2J/\sigma_n$, by deleting and appending a letter. Lemma~\ref{le:stop} therefore gives vanishing covariance of adjacent standardized long blocks. On splitting $S_{n+m}$ the residual is bounded by $B$, so
\begin{equation}\label{eq:rat}
 \sigma_{n+m}^2=(\sigma_n^2+\sigma_m^2)(1+o(1))\quad(\min(n,m)\to\infty),
 \qquad \frac{\sigma_{\lfloor cn\rfloor}^2}{\sigma_n^2}\to c\quad(c>0).
\end{equation}
For the ratio, first iterate for fixed integer multiples. Bounded index changes cost $O(1)$ in standard deviation, giving rational multiples by a common denominator. Bracket a real multiple by two rationals using the first estimate on the positive differences in indices. This also gives the ratio for varying multiples tending to $c>0$.

The exponential bound of Lemma~\ref{le:linear} extends to $\sup_n\E e^{z|Y_n|}<\infty$ for every fixed $z>0$. Split into two halves and use \eqref{eq:rat} to bound both coefficients $\sigma_{\rm half}/\sigma_n$ by some $\rho<1$ eventually. The remaining term is at most $2B/\sigma_n$. By \eqref{eq:qb}, a bound at $z$ gives a bound at $z/\rho$ by multiplying the two half bounds and a constant. Iterate, absorbing finite initial ranges.

For fixed $k$ split $n$ into $k$ blocks of length $m=\lfloor n/k\rfloor$ plus a bounded remainder. Peel off the last characteristic function using Lemma~\ref{le:stop} for the centered exponential, then repeat. The product of preceding exponentials has modulus one. The centering and concatenation errors cost $O_k(1)$ before normalization. Thus for fixed $z$,
\[
 \E e^{izY_n}=\big(\E e^{izY_m/\sqrt k}\big)^k+o(1).
\]
Here changing the argument to $z/\sqrt k$ costs $o(1)$ by \eqref{eq:rat} and the first absolute moment. The factor on the right is $1-z^2/(2k)+O_z(k^{-3/2})$ uniformly for large $m$ by the third moment. Send $n$ and then $k$ to infinity. This proves the normal limit for $S_n/\sigma_n$, with exponential moments even at arguments converging to any fixed real value by uniform integrability.

Linearly interpolate the points $(j/n,S_j/\sigma_n)$ on $[0,1]$. For any fixed partition, the block characteristic functions factor up to $o(1)$ as above. Each block has limiting variance equal to its time length by \eqref{eq:rat}, and a fixed number of concatenation errors costs $o(1)$ after normalization. Thus the interpolated paths have Brownian finite-dimensional limits. Their fourth moments of increments are $O(|s-r|^2)$, using $\norm{S_j-S_i}_4\lesssim\sqrt{j-i}$ by stationarity and defect, and the slope bound $nJ/\sigma_n$ at submesh distances. The greatest increment on the dyadic mesh of size $2^{-l}$ thus has $L^4$ norm $O(2^{-l/4})$. Approximating each time from below by its dyadic truncations bounds the error of the mesh maximum by the sum of the greatest increments over finer meshes. Its $L^4$ norm is therefore $O(2^{-l/4})$, uniformly in $n$. At fixed mesh the expected maxima converge by uniform integrability, and the Brownian mesh maxima increase to the Brownian maximum. Brownian reflection now gives
\begin{equation}\label{eq:max}
 \E M_n/\sigma_n\longrightarrow \sqrt{2/\pi}.
\end{equation}
The same limit holds for the reversed negation by the maximum comparison in Lemma~\ref{le:records}.

\section{The path seen from a weighted maximum}\label{sec:half}

Read the two halves away from the cut. On the left take $(p^R,X\circ\rev)$, on the right $(p,-X)$. Each has the same $\sigma_n,B,J$ as before. In this section $p,X,S$ denote either oriented system. For $y\ge0$ and $t>0$ put
\[
 A_k(y)=\{\min_{0\le j\le k}S_j\ge-y\},\qquad
 Z_k(t)=\sum_{j=0}^k e^{-tS_j},\qquad U_k(t)=1/Z_k(t).
\]
Write $A(y),Z(t),U(t)$ for the infinite versions, with $1/\infty=0$. Lemma~\ref{le:records} gives $\sum_{k\le n}p(A_k(B))\asymp\sqrt{n+1}$ in both orientations. The ordinary law gives zero mass to infinite survival at each fixed barrier, as we show next. A different measure will describe the surviving paths.

The reciprocal $U_k(t)$ is large when the path stays high. The next estimates control how much of the weighted mass can come from a deep minimum or a late return to a low level. We need both estimates because even a path with no deep minimum can have a large $Z_k(t)$ through repeated visits near zero.

\subsection{Bounds on survival and returns}

\begin{lemma}\label{le:tail}
Uniformly in $y,H\ge0$,
\begin{align}
 \sum_{k\le n} p(A_k(y))&\lesssim (1+y)\sqrt{n+1},\label{eq:bar}\\
 \sum_{j\ge0} p(A_j(y),S_j\le H)&\lesssim(1+y+H)^2.\label{eq:return}
\end{align}
For each fixed $y,t$,
\begin{equation}\label{eq:late}
 \lim_{l\to\infty}\sup_{n\ge1}
 \frac1{\sqrt n}\sum_{k=l}^n \E\Big[\1_{A_k(y)}
       \sum_{j=l}^k e^{-t S_j}\Big]=0 .
\end{equation}
\end{lemma}
\begin{proof}
Split a surviving word at a global minimum $j$. Every suffix of the prefix has value at most $B$, $S_j\ge-y$, and the remainder survives at barrier $B$. The sum over all $j$ of the probabilities of the two prefix conditions is $O(1+y)$. Indeed they place $S_j$ within $2B$ of the running minimum, which is at least $-y-2B$. Appending a fixed word of length $d$ with value below $-3B-1$ has uniformly positive conditional probability and lowers that minimum by more than one. In each residue class modulo $d$ the successful intervals have disjoint interiors, so there are at most $\lceil y+2B\rceil+2$ such starts per class on any path. Take expectations and apply the upper cut bound at $j$, then sum the remainder lengths to prove \eqref{eq:bar}. In particular $p(A_k(y))\to0$ by monotonicity.

For \eqref{eq:return}, choose $r=\lceil L(1+y+H)^2\rceil$ with a sufficiently large fixed $L$. Lemma~\ref{le:linear} and the normal limit give $p(S_r<-y-H-B)\ge c>0$ uniformly. After any indicated visit, failure by $j+r$ has conditional probability at least $c/C$. Sum the differences $p(A_j(y))-p(A_{j+r}(y))$, whose total is at most $r$.

Group the inner sum of \eqref{eq:late} by $S_j\le0$ or $H-1<S_j\le H$ for positive integers $H$. Use $H=0$ for the first group. On $A_k(y)$ the word after $j$ survives at barrier $y+H+B$. By \eqref{eq:qb} and \eqref{eq:bar} the contribution of a group after normalization is at most a constant times
\[
 c_H(1+y+H+B)\sum_{j\ge l}p(A_j(y),S_j\le H),
 \qquad c_0=e^{ty},\quad c_H=e^{t(1-H)}\ (H\ge1).
\]
Equation~\eqref{eq:return} gives convergence to zero with a summable majorant. In particular a visit below any fixed height after $l$ while surviving also has vanishing normalized cumulative probability.
\end{proof}

Set $m_k=-\min_{j\le k}S_j$. For every $t,b>0$, $U_k(t)^b\le e^{-tb m_k}$. Grouping by integer parts of $m_k$ in \eqref{eq:bar} yields
\begin{equation}\label{eq:powers}
 \sup_{n:\,\sigma_n>0}\frac1{\sigma_n}\sum_{k\le n}\E U_k(t)^b<\infty,
 \qquad
 \lim_{y\to\infty}\sup_{n:\,\sigma_n>0}\frac1{\sigma_n}\sum_{k\le n}
 \E[\1_{\{m_k>y\}}U_k(t)^b]=0 .
\end{equation}

\subsection{Removing the exponential weight}

\begin{proposition}[Limit on each side of a split]\label{pr:halves}
For either orientation there is a shift-invariant $\sigma$-finite measure $W$, singular to $p$, with infinite mass on every cylinder. For each $t>0$, $Z(t)<\infty$ $W$-almost everywhere. For every cylinder $F$, $b>0$ and $y\ge0$,
\[
 \frac{1}{\sigma_n}\sum_{k=0}^n \E[\1_F U_k(t)^b]
   \longrightarrow\int_F U(t)^b\,\dd W,\qquad
 \frac{1}{\sigma_n}\sum_{k=0}^n p(F\cap A_k(y))
   \longrightarrow W(F\cap A(y)).
\]
Both right sides are finite. The measure is determined by the first limit at $t=b=1$ and the condition $W\{U(1)=0\}=0$.
\end{proposition}

\begin{proof}
We first construct subsequential limits. Section~\ref{sec:unique} shows that they agree up to scale. Section~\ref{sec:normalize} determines that scale from the expected maximum.

For $n$ with $\sigma_n>0$, on the disjoint union of the copies of the path space indexed by $0\le k\le n$, give copy $k$ the measure $\sigma_n^{-1} U_k(1)\,p$. From any subsequence extract a further one on which the path marginals
\[
 \nu_n=\frac1{\sigma_n}\sum_{k=0}^n U_k(1)\,p
\]
converge weakly to a finite measure $\nu$. This is possible by compactness and \eqref{eq:powers}. Along this subsequence we can attach the coordinates $Z_{k-d}(t,T^dx)$ for any fixed finite list of $d\ge0,t>0$, including $d=0,t=1$, omitting $k<d$ at negligible cost. They converge jointly with the path to $Z(t,T^dx)$ under $\nu$, finite almost everywhere.

To verify this, truncate each sum at a fixed $l$. The truncated sums are continuous cylinder functions, and lengths below $l+d$ have vanishing mass. On $m_k\le y$, the error beyond $l$ tends to zero in weighted mass by \eqref{eq:late} and
$|S_{j+d}-S_j\circ T^d|\le dJ+B$. On deeper paths use \eqref{eq:powers} for the mass of that event, then let $y\to\infty$. Thus the weighted mass of any fixed positive truncation error vanishes in the successive limits. The bounded truncations give tightness of the coordinates. In a joint weak limit the open set where a coordinate differs from its fixed truncation by more than $\varepsilon$ has the same upper bound by the open-set inequality. Increasing the truncation identifies that coordinate almost everywhere, proving the assertion for the whole extracted sequence.

In particular $S_j\to+\infty$ $\nu$-almost everywhere. Put $U=U(1)$ and define $W=\nu/U$ on $\{U>0\}$, zero elsewhere. It is $\sigma$-finite by restriction to $U\ge1/M$. It is carried by $\bigcup_{m\ge1} A(m)$, a $p$-null set by \eqref{eq:bar}. For every bounded cylinder function $F$ and each $t,b>0$ we have, on the same subsequence,
\begin{equation}\label{eq:weighted}
 \frac1{\sigma_n}\sum_{k\le n}\E[U_k(t)^b F]\longrightarrow
 \int U(t)^b F\,\dd W .
\end{equation}
Indeed use the ratio $U_k(t)^b/U_k(1)$ in the joint limit. To justify continuous truncation of the denominator at $\delta>0$, the normalized unweighted mass of $A_k(y)\cap\{U_k(1)<\delta\}$ summed over lengths is bounded by
\begin{equation}\label{eq:delta}
 \frac{\delta}{\sigma_n}\sum_{k\le n}\E[\1_{A_k(y)}Z_k(1)]\le C_y\delta
\end{equation}
by \eqref{eq:late} and \eqref{eq:bar} for the initial terms. On $m_k>y$ use \eqref{eq:powers} at the target power $b$. For fixed $y$ the loss at shallow minima therefore tends to zero with $\delta$, and the other loss tends to zero with $y$. Passing first in $n$ for the continuously truncated ratio, then removing the truncation by monotone convergence for $F\ge0$, proves \eqref{eq:weighted}, even for $b<1$. Take differences for general $F$.

The measure $W$ is shift invariant and for any word $w$ of length $d$ and Borel $E$,
\begin{equation}\label{eq:prefix}
 C^{-1}p[w]W(E)\le W([w]\cap T^{-d}E)\le Cp[w]W(E).
\end{equation}
For a bounded cylinder test $G$ and fixed $d$ the shifted sums satisfy
\[
 \frac1{\sigma_n}\sum_{k=d}^n \E\!\left[U_{k-d}(1,T^dx)G(T^dx)\right]
   \longrightarrow \int U(T^dx)G(T^dx)\,\dd W(x).
\]
Indeed in the joint convergence the necessary ratio
$U_{k-d}(1,T^dx)/U_k(1,x)$ is bounded by $de^{dJ}+e^{dJ+B}$, by separating the first $d$ terms in $Z_k(1,x)$. This convergence still holds with a cylinder indicator $\1_{[w]}(x)$ inserted on both sides. Restoring the last $d$ terms of an unshifted sum through $n-d$ costs at most $d\norm{G}_\infty/\sigma_n$, so we use the same extracted subsequence throughout. With $d=1$ and no indicator, stationarity identifies the finite sum with the unshifted sum through $n-1$. Its limit is $\int UG\,\dd W$ by \eqref{eq:weighted}. With the indicator of a word of length $d$ and $G\ge0$, apply \eqref{eq:qb} termwise to compare with $p[w]$ times the unshifted sum through $n-d$. Thus on cylinders we have
\[
 U\,T_*W=U\,W,\qquad
 C^{-1}p[w]\,U\,W\ \le\ U\,(T^d)_*(\1_{[w]}W)\ \le\ Cp[w]\,U\,W.
\]
The weighted measures are finite, so these relations extend to Borel sets. The weight is positive also on the pushed measures since $Z(1,T^dx)\le e^{dJ+B}Z(1,x)<\infty$ for $W$-almost every $x$. Integrate $\min(M,1/U)$ on a Borel set and increase $M$ to recover invariance and \eqref{eq:prefix}.

Finally for every cylinder $F$ and fixed $y\ge0$,
\begin{equation}\label{eq:survive}
 \frac1{\sigma_n}\sum_{k\le n}p(F\cap A_k(y))\longrightarrow W(F\cap A(y)),
 \qquad W(A(y))\lesssim1+y .
\end{equation}
Test the weighted sums with $\1_{F\cap A_l(y)}/\max(U_k(1),\delta)$. On $A_k(y)$ for $k\ge l$ the loss is at most $C_y\delta$ in total by \eqref{eq:delta}. The excess on $A_l(y)\setminus A_k(y)$ is bounded by $\delta^{-1}$ times its weighted mass. For $m_k\le Y$ this event requires a late visit below zero while surviving barrier $Y$, controlled by \eqref{eq:late}. For $m_k>Y$ use \eqref{eq:powers}. Short lengths cost $O(l/\sigma_n)$ at fixed $\delta$. First send $n$ and then $l$ to infinity, using the integrable majorant $U/\delta$ against $W$ for the latter limit. At fixed $\delta$ send $Y\to\infty$ to eliminate the deep-minimum error. Finally let $\delta\downarrow0$ by monotone convergence. Equation~\eqref{eq:bar} proves the upper bound. This argument avoids any continuity assumption on infinite survival sets.

\subsection{Uniqueness up to scale}\label{sec:unique}

Every nonzero candidate $W$ above is ergodic. The argument also applies to a sum of two such measures. In fact \eqref{eq:prefix}, the linear upper bound in \eqref{eq:survive} and $S_j\to+\infty$ persist for the sum. Let $E$ be invariant modulo $W$ with positive mass. There is $y_0$ with $W(E\cap A(y_0))>0$. We claim
\begin{equation}\label{eq:lower}
 W(E\cap A(y))\gtrsim_E 1+y\qquad(y\ \text{large}).
\end{equation}
Stop ordinary paths at their first $S_i<-h$, $h\ge0$. The stopped prefixes have total $p$-mass one by \eqref{eq:bar}, with endpoints in $[-h-J,-h)$. Prepend them to tails in $E\cap A(y_0)$. For each stopped length $d$ the sets $T^{-d}E$ and $E$ agree modulo $W$, so these paths belong to $E$ up to a null set, and their infinite minima are in $[-h-J-B-y_0,-h)$. Their total mass is at least $C^{-1}W(E\cap A(y_0))$ by disjointness and \eqref{eq:prefix}. Choose $h$ spaced by $J+B+y_0+1$ with $h+J+B+y_0\le y$. The bands are disjoint, proving \eqref{eq:lower}.

On a positive finite restriction to $A(z)$ consider an observed prefix $w$ with endpoint $x=X(w)$ large. Survival of the tail at barrier $z+x-B$ suffices and survival at $z+x+B$ is necessary. Thus the conditional probability of $E$ is at least
\[
 C^{-2}\frac{W(E\cap A(z+x-B))}{W(A(z+x+B))}\ge c_E>0
\]
by \eqref{eq:prefix}--\eqref{eq:lower}. Since $x\to\infty$ almost surely, martingale convergence to $\1_E$ gives full measure on $A(z)$. Exhaust by integer $z$ to get ergodicity.

For the noninvertible shift an invariant density need not a priori be an invariant function. Take $W=W_1+W_2$ and $f_*= \dd W_1/\dd W$. Define $\mathcal P h=\dd T_*(hW)/\dd W$ on bounded functions. For $0\le h\le M$, invariance gives $T_*(hW)\le MW$, so the density exists and its integral equals that of $h$, even if infinite. Then $\mathcal P1=1$, $\mathcal P f_*=f_*$, and $D_*=\mathcal P(f_*^2)-f_*^2\ge0$ by Jensen. Since $0\le f_*\le1$,
\[
 \sum_{j=0}^N\mathcal P^jD_*=\mathcal P^{N+1}(f_*^2)-f_*^2\le1,\qquad
 \int D_*\sum_{j\ge0}U(T^jx)\,\dd W(x)\le\int U\,\dd W<\infty ,
\]
where the second inequality follows by multiplying the first by $U$, integrating and using $\int U\mathcal P^jD_*\,\dd W=\int (U\circ T^j)D_*\,\dd W$ and monotone convergence. Put $b_j=e^{-S_j}$ and $R_j=\sum_{i\ge j}b_i$. Almost everywhere $0<R_0<\infty$ and $U(T^jx)\ge e^{-B}b_j/R_j$ by defect. If the series of $b_j/R_j$ converged, the positive factors $1-b_j/R_j$ would eventually be at least $e^{-2b_j/R_j}$. Their product through $j=N-1$ would stay bounded away from zero, contradicting $R_N/R_0\to0$. Hence $D_*=0$. Now $\mathcal P((f_*-f_*\circ T)^2)=D_*$ by pulling out shifted factors. Integration gives $f_*=f_*\circ T$ almost everywhere. Thus ergodicity gives proportionality.

\subsection{The normalization from the maximum}\label{sec:normalize}

Aurzada and Guillotin-Plantard \cite[Lemma~5]{AGP} relate inverse exponential sums to expected maxima by reversing time and differentiating an interpolated logarithm for reversible processes. Here we use a discrete telescoping identity and let the exponential parameter decrease to zero. The two orientations replace the need for a reversible law. The resulting scalar asymptotic fixes the scale of the whole measure because we already have proportionality.

Reverse the oriented system again, without changing its sign. Its prefix values $L_i$ belong to the original or the reversed negated walk, so \eqref{eq:max} holds. Put
\[
 Q_k=\frac{e^{tL_k}}{\sum_{i=0}^k e^{tL_i}} .
\]
For each $k$ separately, reverse the first $k$ letters to obtain an oriented $k$-word with its prescribed law. On this word each $L_k-L_{k-j}$ differs from $S_j$ by at most $B$. Thus $Q_k/U_k(t)\in[e^{-tB},e^{tB}]$. For $k\ge\lceil1/t\rceil$ the last $\lfloor1/t\rfloor+1$ terms give $Q_k\le e^J t$. For sufficiently small $t>0$ this implies
$Q_k\le-\log(1-Q_k)\le e^{Lt}Q_k$ with $L$ independent of $t$. Yet
\[
 \sum_{k=1}^n-\log(1-Q_k)=\log\sum_{i=0}^n e^{tL_i}
 =t\max_{i\le n}L_i+O(\log(n+1)).
\]
At fixed $t$ the initial omissions cost $O_t(1)$. Divide expected values by $\sigma_n$ and apply \eqref{eq:max} and \eqref{eq:weighted} to obtain
\begin{equation}\label{eq:scale}
 \int U(t)\,\dd W=t\sqrt{2/\pi}\,e^{O(t)}\qquad(t\downarrow0)
\end{equation}
with common constants. Thus every candidate is nonzero and the proportionality factor must equal one. Equations~\eqref{eq:weighted} and \eqref{eq:survive} hold along the full sequence. By \eqref{eq:lower} for the whole space and \eqref{eq:prefix}, $W$ has infinite mass on each cylinder. The limit at $t=b=1$ determines the finite measure $U\,W$ on cylinders and hence on all Borel sets. Division by $U$ recovers $W$.
\end{proof}

\section{Reassembling the two halves}\label{sec:split}

Restore the original stationary law. We first compute the limiting weighted sum under independence. Then we compare the true sum to it with a relative error uniform over the outer words. An additive error for each pair would accumulate over a triangle of order $n^2$. Superscripts $L,R$ on $U$ and $W$ denote the two orientations of Section~\ref{sec:half}. Define
\[
 H(u,v)=\frac1{1/u+1/v-1}=\frac{uv}{u+v-uv}\quad(0<u,v\le1),
\]
extended by zero on the axes. For independent half words of lengths $k,m$ and fixed $t>0$ we claim
\begin{equation}\label{eq:product}
 \frac1{\sigma_n^2}\sum_{k+m\le n}\E_\iid H(U_k^L(t),U_m^R(t))
 \longrightarrow D_t=\frac\pi4\int H(U^L(t),U^R(t))\,\dd W_L\,\dd W_R\in(0,\infty).
\end{equation}
On each side consider the finite measure
$\sigma_n^{-1}\sum_{k\le n}\E[U_k(t)\delta_{(k/n,U_k(t))}]$ on $[0,1]^2$. It converges to $\dd\sqrt s$ times the image of $U(t)\dd W$ under $U(t)$. Indeed \eqref{eq:weighted} applies to polynomial tests of the second coordinate, hence to continuous tests. Restriction to $k\le\lfloor cn\rfloor$ multiplies that limit by $\sqrt c$ by \eqref{eq:rat} and Proposition~\ref{pr:halves}. This determines the limit on rectangles and controls mass near zero length. Take the product and restrict to $s+r\le1$, whose boundary is null. The length factor is $\int_0^1\sqrt{1-s}\,\dd\sqrt s=\pi/4$. The remaining integrand $1/(u+v-uv)$ has bounded $3/2$ moment under the product measures by the bound $(uv)^{-3/4}$ for its $3/2$ power and \eqref{eq:powers} with exponent $1/4$. The limiting measures give zero mass to the axes. Truncation proves \eqref{eq:product}, with positivity by \eqref{eq:scale} and finiteness of $Z(t)$ almost everywhere for each fixed $t$.

For a word of length $k+m$ let $q_{k,m}=e^{tS_k}/\sum_{i=0}^{k+m}e^{tS_i}$. The reciprocal counts the central term once. Every other term, read away from $k$, is within factors $e^{\pm tB}$ of the corresponding term of the oriented sum by \eqref{eq:def}. Hence
\begin{equation}\label{eq:soft}
 e^{-tB}\le q_{k,m}/H(U_k^L(t),U_m^R(t))\le e^{tB}.
\end{equation}
The two arguments here are on the same word (Figure~\ref{fig:split}).

\begin{figure}[!hb]
 \centering\input{figures/split.tex}
 \caption{An additive path split at $k=5$. At $t=\log 2$, both sums read away from the peak equal $1+1/2+1/4+1/2+1/4+1/8=21/8$. Counting the peak once gives the split weight $(21/8+21/8-1)^{-1}=4/17$. Removing the shaded two steps starts the shorter right path at the open circle.}
 \label{fig:split}
\end{figure}

Omit $g$ symbols immediately to the right and compute $Z'$ on the remaining $r=m-g$ symbols. For $0<t\le1$ and $r\ge\lceil1/t\rceil$, $Z'\ge e^{-J}/t$. In $Z_m^R$ the portion from index $g$ onwards lies within factors $e^{\pm t(gJ+B)}$ of $Z'$, and earlier terms sum to at most $ge^{tgJ}$. Consequently
\[
 e^{-Lt(g+1)}\le Z_m^R/Z'\le e^{Lt(g+1)}
\]
for a fixed $L$, using $1+gt e^J\le e^{gt e^J}$. Since the denominator of $H$ in reciprocal form is $(Z_k^L-1)+Z_m^R$, the same factors suffice after this replacement in $H$. This relative estimate holds on every pair of outer words, however rare.

By summation over the separated atoms, $\E q_{k,m}$ now lies between the two quantities
\[
 e^{\pm Lt(g+1)}(1\pm\psi(g))\E_\iid H(U_k^L(t),U_r^R(t))
\]
for large $g$, enlarging $L$ to absorb \eqref{eq:soft}. Sum over $k+m\le n$. The omitted terms with $m<g+\lceil1/t\rceil$ cost $O_{g,t}(\sigma_n)$ since $q_{k,m}\le e^{tB}U_k^L(t)$ and \eqref{eq:powers} holds. The corresponding short $r$ terms of the product sum have the same bound. The product limit with total length $n-g$ is unchanged by \eqref{eq:rat}. The exact sum of split weights for each length is one. Therefore
\[
 e^{-Lt(g+1)}(1-\psi(g))D_t
 \le\liminf_n\frac n{\sigma_n^2}\le\limsup_n\frac n{\sigma_n^2}
 \le e^{Lt(g+1)}(1+\psi(g))D_t .
\]
The lower and upper limits are finite and positive by Lemma~\ref{le:linear}. In particular,
\[
 1\le \frac{\limsup_n n/\sigma_n^2}{\liminf_n n/\sigma_n^2}
 \le e^{2Lt(g+1)}\frac{1+\psi(g)}{1-\psi(g)} .
\]
There is no need to estimate $D_t$ as $t\downarrow0$. First send $t\downarrow0$ at fixed sufficiently large $g$, then $g\to\infty$. This proves $\sigma_n^2/n\to v\in(0,\infty)$ without a rate for $\psi$.

\section{Conditioned paths and pressure}\label{sec:pressure}

\begin{corollary}[A fixed barrier under a stationary law]\label{co:persist}
For either oriented stationary system in Section~\ref{sec:half}, in the unbounded case, every cylinder $F$ and $y\ge0$ satisfy
\[
 \sqrt n\,p(F\cap A_n(y))\longrightarrow \tfrac12\sqrt v\,W(F\cap A(y)).
\]
If $W(A(y))>0$, in particular if $y\ge B$, the law conditioned on $A_n(y)$ converges on cylinders to $W|_{A(y)}/W(A(y))$.
\end{corollary}
\begin{proof}
By \eqref{eq:survive} the cumulative sum through $n$ divided by $\sqrt n$ tends to $\sqrt v\,W(F\cap A(y))$. The summands decrease. Bound the $n$th term below by the average from $n+1$ through $\lfloor\lambda n\rfloor$, and above by the average from $\lfloor n/\lambda\rfloor+1$ through $n$. Multiply by $\sqrt n$ and let $n\to\infty$, then $\lambda\downarrow1$. Lemma~\ref{le:records} gives positivity at barrier $B$.
\end{proof}

The positivity condition is necessary. For example, under fair signs take an oriented observable equal to the sum of the signs minus two on nonempty words and zero on the empty word. It has zero drift and defect at most two, yet the first step is always negative, so there is no survival at barrier zero.

The asymptotic uses stationarity, also for the reversed orientation. Comparison of initial laws alone does not transfer its constant. For conditioned limit theorems under H\"older regularity, including harmonic measures on the product with a height coordinate, see Grama, Quint and Xiao \cite[Theorems~1.1, 1.3 and 1.5]{GQX}. Those theorems integrate over initial height and also describe the terminal position. Corollary~\ref{co:persist} fixes the barrier for a word observable. A bounded perturbation of the path can change survival at that barrier, so the representative-sum argument of Section~\ref{sec:main} transfers fluctuation limits only.

\subsection{Changing the initial law}

We record a transfer argument for later use. On a stationary ergodic probability space with shift $T$, let $Y_n$ have a distributional limit and $\norm{Y_n-Y_n\circ T}_1\to0$. For a bounded Lipschitz test $g$, the centered $g(Y_n)$ converge weakly to zero in $L^2$. Indeed the one-step differences tend to zero in $L^2$ by boundedness, so every weak cluster point is invariant and centered. Testing against any bounded initial density transfers the distributional limit. Uniform exponential bounds at each fixed parameter transfer by domination, hence so do the first two moments. In particular for the unbounded symbolic case at zero tilt the standard deviations under the original and stationary versions have ratio tending to one. Almost sure assertions transfer by equivalence.

\subsection{From variance to classical curvature}

By \eqref{eq:qb}--\eqref{eq:def}, the log transform of $f_n$ is additive up to $\log C+|h|B$ at parameter $h$. Thus $K$ exists, is convex and finite by the linear growth of $f_n$, and
\begin{equation}\label{eq:partition}
 \left|\log\E_\mu e^{hf_n}-nK(h)\right|\le\log C+|h|B.
\end{equation}
It is unchanged under comparison of laws. Work first with stationary $p$ and write $\chi(h)=K(h)-ah$. In the unbounded case, for $z_n\to z$ and fixed integer $k\ge1$,
$\log\E_p\exp(z_n S_{kn}/\sigma_n)\to kz^2/2$ by Section~\ref{sec:gauss}. The bounded error in \eqref{eq:partition} could affect the limit at length $n$. More precisely, applying \eqref{eq:partition} at length $kn$ with the cut constant $C_p$ of $p$ gives
\[
 \limsup_n\left|n\chi(z_n/\sigma_n)-z^2/2\right|
 \le (\log C_p)/k .
\]
Sending $k$ to infinity gives
\[
 n\chi(z_n/\sigma_n)\longrightarrow z^2/2 .
\]
Along either sign of $h\to0$ take $n=\lfloor h^{-2}\rfloor$ so $h\sigma_n\to\pm\sqrt v$. Thus
$\chi(h)=vh^2/2+o(h^2)$ and $a=K'(0)$. In the bounded case $\chi\equiv0$ directly.

To tilt, weight the words of length $N$ by $\mu[w]e^{\theta f(w)}$ and normalize. Extend to infinite words arbitrarily. By two cuts and \eqref{eq:partition}, the mass of any prescribed subword in a fixed interval inside these $N$ sites satisfies \eqref{eq:tilt}, uniformly in position and with constants bounded on compact tilt intervals. Average shifts over the $N$ starting positions and take a weak limit. The boundary fraction vanishes at each fixed word length, giving a stationary $p_\theta$ with \eqref{eq:tilt} and hence \eqref{eq:qb}. It is unique since comparable stationary ergodic laws coincide by the ergodic theorem. Summing \eqref{eq:tilt} against $e^{h f(w)}$ on $n$-words gives pressure $K(\theta+h)-K(\theta)$ under $p_\theta$.

The bounded alternative is wordwise, independent of tilt. Applying the preceding proof at every $\theta$ gives differentiability everywhere and the quadratic expansion there. Convexity brackets $K'(\theta+h)$ by the secants at $\theta+h$ with increments $\pm\varepsilon|h|$. Using the expansion, the error from $K'(\theta)+v_\theta h$ is at most $v_\theta\varepsilon|h|/2+o_\varepsilon(|h|)$. Sending $\varepsilon\downarrow0$ proves \eqref{eq:v}.

On $I=[\alpha,\beta]$ the tilted cut constants are bounded and every fixed word has probability bounded away from zero by \eqref{eq:tilt}. The positive insertion chosen for $f-K'(\beta)|\cdot|$ and negative insertion for $f-K'(\alpha)|\cdot|$ work throughout $I$ by monotonicity of $K'$. The step bounds are uniform as well. Thus Lemmas~\ref{le:records} and \ref{le:linear} have common constants there, giving the claimed compact bounds. The iterated logarithm assertion will follow in Section~\ref{sec:lil}.

\section{Similarities and information at a geometric scale}\label{sec:geo}

There are two changes from the symbolic problem. To compare different contraction ratios we stop when the image first reaches a prescribed scale. And when several stopped words give the same map, we must add their probabilities before taking logarithms. The useful replacement for a bounded concatenation defect will be a bound on the number of possible factorizations across a cut.

Let $(\phi_i)_{i\in\mathcal A}$ be contracting similarities of $\R^d$ indexed by the effective alphabet of \eqref{eq:qb}, with ratios $e^{-L_i}$, $0<a\le L_i\le b<\infty$. Write $K_0$ for the compact attractor, $s=\dim_H K_0$, and $L(w)=\sum L_{w_i}$ for the log contraction of a word, also determined by its map. Compose in word order, $\phi_{uw}=\phi_u\circ\phi_w$. Stop at the first prefix with $L(w)\ge t$, taking the empty prefix at $t=0$. Denote its length in letters by $\tau_t$, its map by $W_t$ and the remaining shift by $R_t=T^{\tau_t}$. Write $Z$ for the unique point in the nested images $\phi_{x_1\cdots x_n}K_0$, and $\nu$ for its law under $\mu$. Define
\[
 I_t=-\log p_t(W_t),\quad p_t(u)=\Pr(W_t=u),\quad
 H_t=\E I_t,\quad u_t^2=\Var I_t,\qquad J_t=-\log\nu(B(Z,e^{-t})).
\]
Here $B$ denotes an open ball. The time parameter $t$ henceforth denotes log inverse radius. Count each distinct stopped map once, with $N_t$ their number. Let $P_A(t)$ be the largest number of such maps $u$ for which $uK_0$ meets a single ball of radius $Ae^{-t}$. We consider
\begin{equation}\label{eq:packing}
 \log P_A(t)\lesssim_A d(t)\quad\text{for each fixed }A>0,
 \quad
 d(t)=1,\quad \log(2+t),\quad\text{or}\quad (1+t)^\alpha,\quad 0<\alpha<1/2 .
\end{equation}
The first case is called bounded packing, the second polynomial packing. A sufficient condition for the first is uniform isolation of the identity among relative maps of distinct maps at a common stopping scale. Indeed normalize all meeting maps by the inverse of one of them. Their scale ratios, translations and orthogonal parts lie in a compact region, and their pairwise quotients avoid a fixed neighborhood of the identity. This argument needs comparable geometric scales for unequal ratios.

Use the convex sign for the mesh pressure
\[
 P(q)=\lim_{t\to\infty}t^{-1}\log\sum_Q\nu(Q)^q,\qquad q>0 ,
\]
using half-open mesh cubes of side $e^{-t}$ with positive mass. For both theorems below the limit exists and the local dimension $J_t/t$ tends almost surely to $D=-P'(1)$.

\begin{theorem}[Dependent letters, bounded packing]\label{th:dep}
For $\mu$ as above and $d(t)=1$, $P$ is $C^1$ on $(0,\infty)$. If $D=s$, then $\sup_{t\ge1}\E(J_t-Dt)^2<\infty$ and $P(q)=(1-q)s$ for $0<q\le1$.
If $D<s$, set $\sigma_t^2=\Var J_t$ and $\chi(h)=P(1-h)-Dh$ for $h<1$. Then $\sigma_t\to\infty$ and for $c>0$, $z\in\R$,
\begin{align}
 \sigma_{ct}^2/\sigma_t^2&\to c,\quad
 (J_t-Dt)/\sigma_t\ \Longrightarrow\ \mathcal N(0,1),\label{eq:depclt}\\
 t\chi(z/\sigma_t)&\to z^2/2,\qquad \chi(zh)/\chi(h)\to z^2\quad(h\downarrow0).\label{eq:depchi}
\end{align}
Exponential moments converge at every fixed real argument. For $t>e$ sufficiently large that $\log\log t\,/t$ lies in the range of the positive branch of $\chi$, put
\begin{equation}\label{eq:Ascale}
 l_t=\log\log t,\qquad h_t=\chi^{-1}(l_t/t),\qquad A_t=2l_t/h_t ,
\end{equation}
using the positive inverse near zero. Almost surely $\limsup_{t\to\infty}\pm(J_t-Dt)/A_t=1$ for each sign. In this branch existence of a finite classical $P''(1)=v$ is equivalent to $\sigma_t^2/t\to v$.
\end{theorem}

\begin{theorem}[Independent letters]\label{th:iid}
For independent identically distributed letters of positive probabilities and any bound \eqref{eq:packing}, there is $v\ge0$ with
\begin{equation}\label{eq:expansion}
 \sqrt{\Var J_t}=\sqrt{vt}+O(d(t)),\qquad
 P(1-h)=Dh+\tfrac12 vh^2+o(h^2).
\end{equation}
On a coupling with a standard Brownian motion $\mathcal B$, for every $\varepsilon>0$ almost surely
\begin{equation}\label{eq:asip}
 J_t=Dt+\mathcal B(vt)+O(t^{(2+\alpha)/5+\varepsilon}),
\end{equation}
taking $\alpha=0$ for bounded or polynomial packing. Full dimension $D=s$ implies $v=0$. Under bounded packing $P''(1)=v$ classically and $v>0$ exactly when $D<s$.
\end{theorem}

Bhouri and Heurteaux \cite[Theorems~3.1 and 3.5]{BH} already give the gauge laws for independent letters under the open set condition, with unequal ratios allowed. Leplaideur and Saussol \cite[Main Theorem and Theorem~4.1]{LeSa} prove functional limits for ball information of H\"older equilibrium states, including a conformal repeller case with the full dimension criterion. For positive-$q$ differentiability in the self-similar setting, Wu \cite[Theorems~1.3 and 5.1]{Wu} treats finite type for equicontractive and commensurable systems. The argument here uses incidences of stopped maps at two successive scales. No finite list of relative maps is assumed. For equal ratios and independent letters, the information at successive word lengths is an adapted process whose defect has bounded second moment under bounded packing. In that case compare the defective cocycle variance and central limit theorems of Mathieu and Sisto \cite[Theorems~4.1, 4.2 and 4.4]{MS}.

Here is the proof order. The rest of this section develops the common geometric estimates, including differentiability for bounded packing. Sections~\ref{sec:dependent} and \ref{sec:lil} prove Theorem~\ref{th:dep}. Section~\ref{sec:independent} proves Theorem~\ref{th:iid}, using Theorem~\ref{th:dep} only for strict positivity in the bounded-packing case.

\subsection{Incidence at two cuts}\label{sec:incidence}

Consider the pair $(U,V)=(W_r,W_t\circ R_r)$ and terminal map $Y=W_{r+t}$. The second stop starts a fresh clock at the actual cut, ignoring the first overshoot. Thus $UV$ can extend beyond $Y$. Call a pair and a terminal map partners if they occur together with positive probability. The pair law lies within factors $C^{\pm1}$ of $p_r\otimes p_t$ by \eqref{eq:qb} summed over stopped words. The pair and $Y$ each have at most $M=\exp(O(d(r+t)))$ possible partners in the other variable. Indeed the actual word for $UV$ extends that for $Y$ by a suffix of at most $\lceil2b/a\rceil+2$ letters by overshoot. Given the pair, invert each possible suffix to find the possible $Y$. Given $Y$, append a possible suffix. Any point of the appended image must belong to $UK_0$, leaving at most $P_1(r)$ choices for $U$, and then $V$ is determined. In particular, we count suffix \emph{words} only for a bounded number of letters, even if an arbitrarily long prefix map has many representations.

The same proof for $k$ successive durations uses an overshoot at most $kb$, and removes the possible prefixes successively after choosing a point. For bounded packing the degree is bounded by a constant $M_k$ for fixed $k$.

For coupled finite variables with at most $M$ partners in either direction, say $A,B$ with joint mass $w$ and marginal masses $p_A,p_B$ at the observed atoms, we have
\[
 (-\log p_B)-(-\log p_A)
   =-\log(w/p_A)+\log(w/p_B).
\]
Each conditional negative logarithm has upper tail at most $e^{-x}$ above $\log M+x$, by counting atoms. Therefore
\begin{equation}\label{eq:join}
 I_{r+t}=I_r+I_t\circ R_r+E_{r,t},\qquad
 \Pr\{|E_{r,t}|>L d(r+t)+x\}\le 2e^{-x}\qquad(x\ge0)
\end{equation}
for some fixed $L$, absorbing the log pair comparison. For bounded changes of $t$ the stopped maps differ by a bounded suffix and the two-way degree is bounded, so $I_{t+h}-I_t$ has a uniform exponential tail for bounded $h$ with both times nonnegative. Under stationarity the same holds for $I_t\circ T-I_t$ by removing the first letter and adjusting a bounded suffix, with bounded choices in both directions. All information variables $I_t$ are $O(1+t)$ by iterating \eqref{eq:qb} on letters.

Put $F_t(q)=\log\sum p_t(u)^q$. Refining a mass into at most $M$ parts changes its $q$-sum by a factor between $1$ and $M^{1-q}$ in the appropriate order. Refine both marginals to the joint atoms. The changes have the same sign, so
\begin{equation}\label{eq:F}
 |F_{r+t}(q)-F_r(q)-F_t(q)|\le q\log C+L|1-q|d(r+t).
\end{equation}
At $q=0$ this is the count estimate for $\log N_t$. In the independent case take $C=1$.

We will use the following elementary summation repeatedly. If $G$ is locally bounded and has additive error $O(d(r+t))$, then $2^{-j}G(2^jt)$ converges by telescoping and differs in the limit from $G(t)$ by $O(d(t))$ since $\sum_j2^{-j}d(2^jt)\lesssim d(t)$. The limit is additive and locally bounded, hence linear. The proof also works for error $(1+t)^{1/2}d(t)$ since $\alpha<1/2$. In \eqref{eq:F} the constant $q\log C$ sums with weights $2^{-j-1}$, while $|1-q|$ factors out of the error sum involving $d$. Thus for the pressure at $q>0$ and the count at $q=0$, respectively,
\begin{equation}\label{eq:Ferror}
 |F_t(q)-tP(q)|\lesssim q\log C+|1-q|d(t),\qquad \log N_t=s t+O(d(t)).
\end{equation}
To identify the pressure, couple a stopped map to the sampled mesh cube. Each image meets boundedly many cubes by diameter and each cube has at most $\exp(O(d(t)))$ map partners by packing. The refinement estimate gives the same limit, which is convex by the finite sums.

To identify the count rate, temporarily denote it by $s_*$. The images cover $K_0$, so $s\le s_*$. If $0<\eta<s_*$, choose $T\to\infty$ along approximate records where $N_T e^{-(s_*-\eta)T}$ is at least half its supremum through $T$. These exist by growth and local boundedness. Give equal mass to one point per distinct map at $T$. For fixed $t$ and $T>t+b$ a prefix map $u$ at $t$ has at most $N_{T-L(u)}$ descendants, of proportion at most $2e^{-(s_*-\eta)L(u)}$ by the record choice. Thus an open ball of radius $e^{-t}$ has mass at most $2P_1(t)e^{-(s_*-\eta)t}$, also in a weak subsequential limit. Since $\log P_1(t)=o(t)$ the mass distribution bound and $\eta\downarrow0$ give $s\ge s_*$. If $s_*=0$ the covering bound suffices.

Finally fix $c>\max(1,\diam K_0)$. The sampled image at $t+\log c$ fits inside the ball defining $J_t$. Its neighbors, images at that scale within distance $e^{-t}$, form a symmetric relation of degree at most $\exp(O(d(t)))$ by packing and diameter. The expected ratio of ball mass to sampled map mass is at most that degree, by summing the neighboring probabilities over sampled maps. Using also the fixed time change above gives
\begin{equation}\label{eq:ball}
 \Pr\{|J_t-I_t|>L d(t)+x\}\le L e^{-x/L}\qquad(x\ge0)
\end{equation}
after increasing $L$. This also covers $0\le t\le1$, since $d(t)\ge\log 2$ and both information functions are uniformly bounded on that interval.

\subsection{Differentiability at positive orders for bounded packing}\label{sec:q}

Fix $q>0$ and tilt the stopped maps by $p_t(u)^q e^{-F_t(q)}$. Under this law $I_t/t$ has compactly bounded range for $t\ge1$. Put $a_q=-P'_+(q)$ and $b_q=-P'_-(q)$. For each fixed real $z$ its log transform at $z$ is
\[
 F_t(q-z/t)-F_t(q)=t[P(q-z/t)-P(q)]+O_q(1).
\]
The error bound is common to all fixed $z$ once $t$ is sufficiently large depending on $z$, by \eqref{eq:Ferror}. The main term tends to $zb_q$ for $z>0$ and $za_q$ for $z<0$. Hence every subsequential limit is supported on $[a_q,b_q]$ and gives each endpoint at least a fixed positive mass. Indeed send $z\to\pm\infty$ in the limiting bounds after removing the respective endpoint exponential.

If $a_q<b_q$, fix one terminal limit and split at $\theta t$, $0<\theta<1$. Refine its subsequence so the two component laws converge as well. Raise the joint atom masses $w$ of the pair and terminal map to power $q$ and normalize. Each induced marginal is comparable to its own $q$-tilt by the bounded-degree refinement estimate. The pair tilt in turn is within factors $C^{\pm2q}$ of the product of the separate tilts. On either side, incident atoms of mass $w<m e^{-\delta t}$ at a marginal mass $m$ contribute at most $Mm^q e^{-q\delta t}$ before normalization. Summing over that marginal and dividing by the joint $q$-sum gives an upper bound $O_q(e^{-q\delta t})$ by the same refinement estimate. Outside the two exceptional sets the joint negative log mass lies within $\delta t$ of both marginal values. Thus the two marginal negative log masses differ by $o(t)$ in tilted probability. The pair log mass differs from the sum of the two component log masses by at most $\log C$.

Thus neighborhoods of $\theta a_q+(1-\theta)b_q$ have a common positive lower mass in the terminal limit. More precisely, take open neighborhoods of radius $\delta$ about the two endpoints for the components, then a closed neighborhood of radius $2\delta$ about their combination for the terminal law. The product law of the component tilts gives the two open sets together a probability bounded below in the limit by the product of the endpoint masses. The joint tilt preserves a fixed fraction of it. Using $\delta/2$ in the preceding exceptional sets, the terminal distance is at most $\delta+\delta/2+(\log C)/t<2\delta$ for large $t$, apart from probability $o(1)$. The upper comparison of the induced terminal law to the terminal tilt and the closed-set bound under weak convergence transfer this lower bound to the fixed terminal limit. Shrinking $\delta$ gives an atom of mass bounded below independently of $\theta$. Infinitely many distinct atoms of that size are impossible. Hence $P$ is differentiable, and $C^1$ by convexity. In particular $H_t/t\to D=-P'(1)$ by convex secants applied to $F_t/t$, and $D\le s$ by $H_t\le\log N_t$.

\section{Dependent codes at stopping times}\label{sec:dependent}

Throughout this section assume bounded packing and first take $\mu$ stationary. With $u_t=\sqrt{\Var I_t}$, taking $L^2$ distance to constants in \eqref{eq:join} and using the lower pair comparison yields
\begin{equation}\label{eq:loweru}
 u_{r+t}\ge C^{-1/2}(u_r^2+u_t^2)^{1/2}-L .
\end{equation}
Thus either $u_t$ is bounded or $u_t\to\infty$, by fixing one arbitrarily large value in the latter case.

\subsection{Bounded variance forces full dimension}

Suppose $\sup_t u_t<\infty$. At a stopping cut the future law is bounded by $C\mu$ by \eqref{eq:qb}. Thus $\E(I_t\circ R_r)-H_t=O(1)$ and \eqref{eq:join} makes $H_t$ additive up to a constant. By the dyadic argument $H_t=Dt+O(1)$, so $X_t=I_t-Dt$ is bounded in $L^2$.

Fix a duration $m>0$ and one stopped map $x$ at $m$. For $0\le l\le N-m$ use three successive durations $l,m,r=N-m-l$, with maps $U,X,V$, and write $Y=W_N$. Define
\[
 B_l(x)=\sum_{u,v}\sum_{y} p_N(y)
\]
where $u,v$ range over their supports and $y$ ranges, once per triple, over the supported terminal partners of $(u,x,v)$. These quantities are piecewise constant in $l$ on the finite interval. The three-cut bound gives $\sum_x B_l(x)\le M_3$. Conditional on $X=x$ the exterior pair is dominated by $C^4 p_l\otimes p_r$ by two cuts. Hence
\[
 \E\left[\frac{p_N(Y)}{p_l(U)p_r(V)}\,\middle|\,X=x\right]\le C^4 B_l(x).
\]
Jensen's inequality and the exterior $L^2$ bounds give
\begin{equation}\label{eq:exterior}
 \E[X_N\mid X=x]\ge-Dm-\log B_l(x)-O(1)
\end{equation}
uniformly. This avoids conditioning a tail bound in \eqref{eq:join} on a rare map.

The fraction of cuts with $X=x$,
\[
 B_N^*=\frac1{N-m}\int_0^{N-m}\1_{\{W_m\circ R_l=x\}}\dd l ,
\]
converges in $L^2$ to a positive constant at fixed $m,x$. Indeed the interval of $l$ for which $\tau_l=k$ has length $L_{x_k}$, here writing $x_k$ for a sampled letter. Apply the ergodic theorem to the lengths and to their products with $\1_{\{W_m\circ T^k=x\}}$, with a final partial interval of bounded length. Boundedness gives $L^2$ convergence and $\Pr(X=x)\ge C^{-2}p_m(x)$ gives positivity. Therefore $\E[X_N B_N^*]/\E B_N^*=\E X_N+o(1)$ by the $L^2$ bound. This is the average of the left side of \eqref{eq:exterior} weighted by $\Pr(X=x)$. Denote normalized averaging with these weights by $\langle\cdot\rangle_x$. By Jensen and \eqref{eq:exterior},
\[
 -\log\langle B_l(x)\rangle_x
 \le \langle-\log B_l(x)\rangle_x
 \le Dm+\frac{\E[X_N B_N^*]}{\E B_N^*}+O(1)\le Dm+O(1).
\]
The last bound holds for sufficiently large $N$ depending on $m,x$, with a constant independent of them. Since $C^{-2}p_m(x)\le\Pr(X=x)\le C^2p_m(x)$, the normalized weights are bounded by $C^4$ times uniform. Therefore
\[
 c e^{-Dm}\le\frac1{N-m}\int_0^{N-m}B_l(x)\,\dd l .
\]
Take $N$ large simultaneously for the finitely many $x$ at fixed $m$ and sum to obtain $c N_m e^{-Dm}\le M_3$. Letting $m\to\infty$ proves $s=D$.

\subsection{Divergent variance and the clock}

Suppose now $u_t\to\infty$. Let $Y_t=(I_t-H_t)/u_t$. The one-symbol estimate in Section~\ref{sec:incidence} gives $\norm{Y_t-Y_t\circ T}_2=O(1/u_t)$. It follows that
$\norm{Y_t^2-Y_t^2\circ T}_1\le2\norm{Y_t-Y_t\circ T}_2$.
Lemma~\ref{le:stop} applies to $Y_t$, $Y_t^2-1$ and centered bounded Lipschitz functions of $Y_t$. In particular $\E(Y_t\circ R_r)=o(1)$ and $\E(Y_t^2\circ R_r)=1+o(1)$ uniformly in $r$, and $\E[Y_r(Y_t\circ R_r)]=o(1)$ for large $r,t$. Inserting these estimates in \eqref{eq:join} gives
\begin{align}
 u_{r+t}^2&=(u_r^2+u_t^2)(1+o(1))\quad(\min(r,t)\to\infty),\label{eq:ut}\\
 H_{r+t}-H_r-H_t&=o(u_t)\quad(t\to\infty)\ \text{uniformly in }r .\label{eq:Ht}
\end{align}
As in \eqref{eq:rat}, $u_{ct}^2/u_t^2\to c$ also for varying ratios tending to $c>0$. Further $H_t-Dt=o(u_t)$. To see this telescope $2^{-j}H_{2^jt}$ up to its limit $Dt$ using \eqref{eq:Ht} and $u_{2t}\le\beta u_t$ eventually with $\sqrt2<\beta<2$.

For completeness we give the moment argument, since this join error has only a tail bound. Fix $\rho<1$ with $u_t/u_{2t}\le\rho$ eventually. Then
\[
 Y_{2t}=(u_t/u_{2t})(Y_t+Y_t\circ R_t)+D_t^*,
 \qquad D_t^*=(E_{t,t}+2H_t-H_{2t})/u_{2t}.
\]
The remainder has uniformly bounded exponential moments at any given absolute argument for sufficiently large $t$ by \eqref{eq:join} and \eqref{eq:Ht}. For arbitrarily large even $p$ choose $(1+C)\rho^p<1$. With $M=\E|Y_t|^p$, the pure powers before rescaling contribute at most $(1+C)M$. Mixed terms of degrees $j,p-j$ cost at most a constant times the product of their separate absolute moments by the upper pair bound. A degree $d\le2$ costs at most one and $2<d<p$ costs at most $M^{(d-2)/(p-2)}$ by interpolation. Thus the mixed terms are $O_p(M^\gamma)$ with $\gamma<1$. Taking $p$th roots and using Minkowski yields a contraction for large norms and a bounded output for bounded norms. Choose $t_*$ large enough for the ratio and remainder bounds in use and for $u_t\ge1$ throughout $t\ge t_*$. On $[t_*,2t_*]$, $I_t=O(1+t)$ makes $Y_t$ uniformly bounded. Iteration down to this interval gives all fixed moment bounds.

Choose $p>1$ now with $p\rho<1$ and conjugate $p'$. If $\E e^{z|Y_t|}\le2$, then
\[
 \E(e^{p\rho z|Y_t|}-1)
 \le p\rho z\norm{Y_t}_{1/(1-p\rho)}2^{p\rho}=O(z).
\]
Apply the upper pair bound to the product exponential minus one. Indeed with $G=\exp(p\rho z|Y_t|)$ the nonnegative test on two blocks is $G_1G_2-1$, so
\[
 \E\big[G(G\circ R_t)\big]-1\le C\big((\E G)^2-1\big)=O(z).
\]
The subtraction keeps the constant term equal to one. H\"older with $p,p'$ for the main term and remainder gives $\E e^{z|Y_{2t}|}\le1+O(z)$ for small $z>0$, using the remainder's uniform exponential bound. Choose $z$ small enough to close induction at two and cover the initial compact interval. For larger fixed $z$ the same H\"older estimate transfers an eventual bound at $p\rho z$ to one at $z$. Finite repetition gives all fixed arguments.

For fixed $k$ use $k$ successive stops of duration $m=t/k$. Their information sum differs from $I_t$ by $O_k(1)$ in $L^2$ by the $k$-cut bound and \eqref{eq:qb}. Their centering error $kH_m-H_t$ is $o(u_t)$. The last block starts at the composition of the preceding $k-1$ stops, which is a prefix stopping time even though it may differ from $\tau_{(k-1)m}$, so Lemma~\ref{le:stop} factors its characteristic function from all preceding ones. Repeat and use $u_m/u_t\to1/\sqrt k$ and the Taylor argument of Section~\ref{sec:gauss}. This gives the normal limit with exponential moments for $(I_t-Dt)/u_t$. If $D=s$, counting gives $\Pr(I_t-Dt>x)\lesssim e^{-x}$ by \eqref{eq:Ferror}, contradicting that limit. Thus the divergent case is exactly $D<s$. In the bounded case the tangent bound and $\sum p_t(u)^q\le N_t^{1-q}$ give the claimed affine portion of $P$.

In the divergent case apply the length-$kt$ argument of Section~\ref{sec:pressure} to \eqref{eq:Ferror}. It gives $t\chi(z_t/u_t)\to z^2/2$ whenever $z_t\to z$. For $h\downarrow0$ use the first integer $n$ with $u_n\ge1/h$. Then $n\to\infty$ and $1\le hu_n<u_n/u_{n-1}\to1$, proving $\chi(zh)/\chi(h)\to z^2$ for either sign of $z$. In addition
\[
 \frac{\chi(1/u_t)}{(1/u_t)^2}\sim\frac{u_t^2}{2t},\qquad
 \frac{\chi(\pm h)}{h^2}\sim\frac{u_n^2}{2n}.
\]
If $P''(1)=v$ exists, the first relation gives $u_t^2/t\to v$. Conversely that variance limit and the second relation give $\chi(\pm h)=vh^2/2+o(h^2)$, including when $v=0$. Since $P$ is differentiable on a neighborhood of one, the convex secant argument of Section~\ref{sec:pressure} gives the classical second derivative.

For a comparable nonstationary source all map and ball informations change pointwise by $O(1)$. Apply the initial-density argument of Section~\ref{sec:pressure} to $Y_t$ with the one-step bound above. In the divergent case the exponential bounds transfer by domination and the standard deviations are asymptotically equivalent. By \eqref{eq:ball} the same holds for ball information, since the normalized error vanishes in $L^2$ and has bounded exponential moments of every fixed order eventually. The bounded case follows by domination. It remains to give the almost sure results.

\section{The iterated logarithm and gauge measures}\label{sec:lil}

The last part of Theorem~\ref{th:symbol} uses only the symbolic estimates through Section~\ref{sec:pressure}. We give a common proof for the unbounded symbolic case and the dependent geometric case $D<s$. In the former take $X_n=S_n$, $u_n=\sigma_n$, $\chi(h)=K(h)-ah$ under the stationary law in question, translating pressure for a tilt. In the latter take $X_t=I_t-Dt$ and use integer nominal times here. In both cases $\chi(0)=\chi'(0)=0$, $\chi(h)>0$ for small nonzero $h$ by the transform limits and convexity, and $\chi(zh)/\chi(h)\to z^2$ for every real $z$ as $h\downarrow0$. Thus the positive inverse in \eqref{eq:Ascale} exists for small arguments. Monotonicity and bracketing at constant multiples of $h_t$ give $h_{ct}/h_t\to c^{-1/2}$ and $A_{ct}/A_t\to\sqrt c$. The function $A_t$ is eventually increasing, and $\log t=o(A_t)$, $A_t=o(t)$ by iterating the ratio at $c=2$. In the symbolic case $A_n\sim\sqrt{2vn\log\log n}$.

For $m/n\to d>0$ we have, by \eqref{eq:partition} or \eqref{eq:Ferror},
\[
 l_n^{-1}\log\E e^{z h_n X_m}\longrightarrow dz^2,\qquad
 l_n^{-1}\log\Pr(\pm X_m>\lambda A_n)\longrightarrow-\lambda^2/d
 \quad(\lambda>0).
\]
For the second assertion use Chernoff for the upper bound. Under exponential tilt by $z h_n X_m$, $h_n X_m/l_n$ concentrates at $2dz$, since the transform at $z\pm\eta$ bounds the two deviations exponentially for sufficiently small $\eta>0$. Undo the tilt on a neighborhood of $2dz$ strictly inside the target tail and approach its endpoint $\pm2\lambda$ to get the reverse bound.

We need $u_N=o(A_N)$. For each fixed $K>0$, $N\chi(K/u_N)\to K^2/2$ whereas $l_N\to\infty$. Hence $h_N>K/u_N$ and convexity gives
\[
 A_N/u_N=2N\chi(h_N)/(h_Nu_N)\ge 2N\chi(K/u_N)/K\longrightarrow K
\]
on the right. Also $\sup_{m\le N}\E X_m^2=O(1+u_N^2)$ by Lemma~\ref{le:linear} or by \eqref{eq:loweru} and $H_m-Dm=o(u_m)$.

Fix one sign and the first integer $k\le N$ at which $\pm X_k>(1+\varepsilon)A_N$. This event at $k$ is determined by the stopped word there. Given that prefix the remaining fresh block of duration $N-k$ has law dominated by $C$ times its ordinary law, hence signed value at least $-\varepsilon A_N/4$ with probability at least $1/2$ for all large $N$. The joining error need not have a small conditional tail at this random crossing. Instead, by a union bound, all $N$ deterministic joins have error at most $\varepsilon A_N/4$ simultaneously except on an event of probability $O(N e^{-c\varepsilon A_N})$ by \eqref{eq:join} or bounded defect. Thus
\[
 \tfrac12\Pr\big(\max_{k\le N}(\pm X_k)>(1+\varepsilon)A_N\big)
 \le\Pr(\pm X_N>(1+\varepsilon/2)A_N)+O(N e^{-c\varepsilon A_N}).
\]
The right side is summable along $N_j=\lfloor b_0^j\rfloor$ for any $b_0>1$ since $l_{N_j}=\log j+O(1)$. Borel--Cantelli and bracketing successive scales give the upper bound one on letting $b_0\downarrow1$ and $\varepsilon\downarrow0$ through countable choices.

Conversely take $0<\varepsilon<1$ and $b_0$ so large that $2/\sqrt{b_0}<\varepsilon/2$ and $(1-\varepsilon/2)^2/(1-1/b_0)<1$. After the stop at $N_{j-1}$ require a fresh block of duration $N_j-N_{j-1}$ to exceed $(1-\varepsilon/2)A_{N_j}$ in the chosen sign. Conditional on the stopped prefix the probability is at least $C^{-1}$ times the ordinary probability. These deterministic lower bounds have divergent sum even over even $j$ by the tail limit. Use only even $j$ since a nominal block can overrun the actual endpoint. A preceding selected block ends by $N_{j-2}+2b$ in geometric time, hence is revealed at the current start eventually. Iterating conditional failure bounds gives infinitely many successes almost surely. The unconditional join errors are $O(\log j)$ eventually by Borel--Cantelli. The preceding value costs at most $2A_{N_{j-1}}$ eventually by the upper bound. We obtain the lower bound $1-\varepsilon$ for the signed limsup and then let $\varepsilon\downarrow0$ for both signs.

This finishes Theorem~\ref{th:symbol}. For Theorem~\ref{th:dep} the ball error \eqref{eq:ball} is $O(\log n)$ almost surely at integer times. Monotonicity of ball information and consecutive ratios of $A_t$ extend the result to all real times. Exact dimension follows from $A_t=o(t)$ or, when $D=s$, by the bounded $L^2$ estimate and Borel--Cantelli at integers followed by monotonicity. All almost sure statements transfer by equivalence and bounded changes of information. In the deficit case $D>0$, since otherwise the tangent bound and $P(q)\le0$ for $q>1$ force $P(q)=0$ there, contradicting \eqref{eq:depchi}.

\subsection{From cylinders to balls}\label{sec:grid}

For Corollary~\ref{co:information} the compact set of points obtained from nested closures of allowed cubes is the support in $\R^d$ by positivity of every allowed cylinder and shrinking diameters. In each coordinate some allowed digit differs from $\ell-1$, since otherwise that coordinate would equal $1$ almost surely. Thus under the uniform product law on allowed digits the probability of an eventual tail of $\ell-1$ in any coordinate is zero. The resulting homogeneous law gives mass $\asymp g^{-n}$ to balls of radius $\ell^{-n}$ centered there. Indeed only boundedly many closed level-$n$ cubes meet a ball, and one cylinder a fixed number of levels deeper lies inside. Thus the dimension is $\delta$ by covering and the mass bound, and the homogeneous law is comparable to $\sH^\delta$ there by the same ball estimates and disjoint ball selection.

For the sampled cube of $m$, the sum of masses of its level-$n$ neighbors within distance $\ell^{-n}$ divided by its mass has bounded expectation by symmetry and bounded degree. Markov's inequality and Borel--Cantelli bound this ratio eventually by $n^2$. A fixed number of extra digits puts a subcube inside the ball with comparable mass by \eqref{eq:qb}. Thus ball and cylinder information differ by $O(\log n)$ almost surely. This proves the dimension assertion and, for $D<\delta$, gives the two signed ball limsups at times $t=\log(1/r)$ with scale
\[
 A_t=\sqrt{2\tau''(1)t\log\log t}.
\]
Indeed $t=n\log\ell$ on grid scales, and monotonicity gives the intervening radii.

\begin{corollary}[Strict gauge thresholds]\label{co:gauge}
In either deficit case just proved, use the corresponding ball scale $A_t$ and put $G_c(r)=r^D\exp(c A_{\log(1/r)})$ near zero. Use $\sH^G$ for Hausdorff measure with cost $G(\diam E)$ and $\sP^G$ for packing measure obtained by countable covers from the small-scale premeasure of disjoint balls, with cost $G(2r)$. Writing $\lambda$ for the measure, we have
\[
 \begin{array}{lll}
 \lambda\ll\sH^{G_c}&(c>1),&\lambda\perp\sH^{G_c}\quad(c<1),\\
 \lambda\ll\sP^{G_c}&(c>-1),&\lambda\perp\sP^{G_c}\quad(c<-1).
 \end{array}
\]
No conclusion is asserted at the two equality thresholds.
\end{corollary}
\begin{proof}
For \eqref{eq:Ascale}, concavity of $\chi^{-1}$ and monotonicity of $l_t$ and $l_t/t$ give $1\le A_z/A_t\le z/t$ for large $z\ge t$ (apply concavity at the ratio $(l_z/z)/(l_t/t)$). The grid scale has the same bounds eventually. Since $A_t/t\to0$ and $D>0$, the gauges are eventually increasing in $r$ and doubling. In the grid deficit case $D>0$ follows from at least two letters and a uniform upper conditional probability below one by \eqref{eq:qb}.

The upper density $\limsup_{r\downarrow0}\lambda(B(x,r))/G_c(r)$ is zero for $c>1$ and infinite for $c<1$, by the signed limsups. The lower density is zero for $c>-1$ and infinite for $c<-1$. For Hausdorff absolute continuity restrict to sets with a uniform eventual upper bound and apply the covering definition. For singularity take balls of density above $M$ at arbitrarily small scales on a full-measure set, select disjoint balls with fivefold dilates covering it, and bound the cost by $O(1/M)$ by doubling.

For packing absolute continuity take any subset of the lower-density-zero set. Select disjoint small balls centered there whose fivefold dilates cover it and satisfy $\lambda(B(x,5r))\le G_c(5r)$, choosing the radius before dividing by five. Doubling bounds outer mass by a constant times packing premeasure and the comparison survives countable covers. For packing singularity take increasing Borel sets of full union mass on which every sufficiently small ball centered there has mass at least $M G_c(r)$ at a uniform scale. Such sets can be defined using rational radii and continuity from below for open balls. Each has packing premeasure $O(1/M)$ by disjointness, so their union has packing measure $O(1/M)$ by continuity from below. Intersect these unions over integer $M$.
\end{proof}

\section{Independent letters and growing packing}\label{sec:independent}

Assume independent identically distributed letters and \eqref{eq:packing}. Fresh continuation at a stop is independent, so \eqref{eq:join} gives an additive error $O(d(r+t))$ for $H$. Hence $H_t=Dt+O(d(t))$ for some $D\le s$. We will identify this $D$ with $-P'(1)$ also under growing packing. Write $X_t=I_t-H_t$ and $V_t=u_t^2$. By independence and Minkowski,
\begin{equation}\label{eq:root}
 \left|\sqrt{V_{r+t}}-\sqrt{V_r+V_t}\right|\lesssim d(r+t).
\end{equation}
Halving down to $[1,2]$ gives $V_t=O(t)$ for $t\ge1$ since $d(t)/\sqrt t$ is summable along geometric progressions uniformly from that interval. Squaring \eqref{eq:root} gives additive error $O(\sqrt{1+t}\,d(t))$ at total time $t$. Dyadic summation yields $V_t=vt+O(\sqrt{1+t}\,d(t))$. Iterating \eqref{eq:root} upwards now gives
\[
 |\sqrt{V_t}-\sqrt{vt}|\lesssim\sum_{j\ge1}2^{-j/2}d(2^jt)\lesssim d(t).
\]
Equation~\eqref{eq:ball} transfers the bound to $J_t$. Also $\E|X_t|^p=O_p(t^{p/2})$ for every even $p\ge2$, $t\ge1$. Induct on $p$. Expanding the independent half sum gives two pure moments and mixed terms $O_p(t^{p/2})$ by centering and lower moments. Take $p$th roots, add $O_p(d(t))$ for the centered join error and divide by $\sqrt t$. The inherited coefficient $2^{1/p-1/2}$ is less than one for $p>2$, proving the induction.

\subsection{Coupling the geometric clock to Brownian motion}

Use $\alpha=0$ also for polynomial packing and put
\[
 \gamma=\frac{3/2+2\alpha}{1-2\alpha},\qquad
 m_j=\lceil j^\gamma\rceil+\lceil2b\rceil+1,\qquad T_j=\sum_{i\le j}m_i\asymp j^{\gamma+1}.
\]
With $T_0=0$, at $T_{j-1}$ let $\delta=L(W_{T_{j-1}})-T_{j-1}$. The next actual segment $A_j^*$ stops at $m_j-\delta$. After it stops, append independent auxiliary letters until the segment reaches $m_j$, giving map $Q_j$. If $L(A_j^*)\ge m_j$ no padding is needed, since every proper prefix has length in the contraction clock below $m_j-\delta$. The real code resumes without these auxiliary letters. Given the past including earlier auxiliary letters, the real segment reads fresh independent letters until the first crossing of $m_j-\delta$. At that stop the auxiliary continuation has the same law as fresh letters and is independent of the real segment. Thus the padded map has law $p_{m_j}$ conditionally on the past, so the $Q_j$ are independent. The conditional segment information $-\log p_{m_j-\delta}(A_j^*)$ differs from $-\log p_{m_j}(Q_j)$ by $O(\log j)$ almost surely eventually, by the bounded-suffix comparison conditionally on the past. Further,
\[
 I_{T_{j-1}}-\log p_{m_j-\delta}(A_j^*)-I_{T_j}
\]
is the conditional negative log probability of the pair of prefix and actual segment given its product. Indeed $\delta$ is determined by the prefix map. Prefix packing bounds the number of pairs by $P_1(T_{j-1})$, so this difference is $O(d(T_{j-1})+\log j)$ eventually by Borel--Cantelli. With $\xi_j=-\log p_{m_j}(Q_j)-H_{m_j}$ we have
\begin{equation}\label{eq:sumxi}
 I_{T_j}-DT_j=\sum_{i\le j}\xi_i+O\big(j^{1+\alpha(\gamma+1)}+j\log(2+j)\big)\quad\text{almost surely}.
\end{equation}

Embed these centered independent finite laws by successive exits of a standard Brownian motion $\mathcal B$. For a nondegenerate law with masses $p(-x),p(y)$, $x,y>0$, choose the interval $(-x,y)$ with probability $(x+y)p(-x)p(y)/\E\xi_j^+$, assigning any atom at zero to a zero-time stop. For a degenerate law always stop immediately. The interval probabilities sum to $\Pr(\xi_j\ne0)$ since the positive and negative first moments balance. The exit probabilities $y/(x+y)$ and $x/(x+y)$ reproduce the masses upon summing, and the mean duration is $xy$ for the chosen interval. These formulas follow by stopping Brownian motion and its square minus time, first at bounded times. For duration $\zeta$ and an interval fixed in advance,
\[
 \E\zeta^2=2\E\int_0^\zeta (\zeta-s)\,\dd s
 \le 2(x+y)^2\E\zeta=2xy(x+y)^2
\]
by conditioning at $s$ on survival and the current position. The expected remaining duration is the product of the distances to the two endpoints. The upper bound for $\E\zeta^2$ is at most eight times the conditional fourth moment $xy(x^2-xy+y^2)$ of exit position. With independent choices and the strong Markov property, durations are independent with means $V_{m_j}$ and second moments $O(m_j^2)$. Glue this joint law to the codes by conditioning on the sequence $(\xi_j)$, which is legitimate on standard Borel spaces and preserves the joint law of the durations and Brownian motion.

For every small $\eta>0$ the total duration through $j$ equals $vT_j+O(j^{\gamma+1/2+\eta})$ almost surely. Indeed $\sum_{i\le j}m_i^2=O(j^{2\gamma+1})$ gives this for centered durations by Kolmogorov's maximal inequality on dyadic ranges and Borel--Cantelli. The bias is $O(j^{1+\gamma(1/2+\alpha)}\log(2+j))$ by the variance estimate and is smaller since $\gamma(1/2-\alpha)>1/2$. Brownian oscillation on windows of length $j^{\gamma+1/2+\eta}$ up to time $O(j^{\gamma+1})$ is $O(j^{\gamma/2+1/4+\eta})$ almost surely by reflection and a union bound on overlapping double windows. Indeed the bound for exceeding this oscillation on one double window is $O(\exp(-c j^\eta))$, and only polynomially many windows are needed. Taking integer multiples of the window length and of the time horizon covers the almost surely finite random constants in these estimates. This controls the approximation at cuts since $1+\alpha(\gamma+1)=\gamma/2+1/4$.

For every integer offset $0\le h\le m_j$ simultaneously, \eqref{eq:join} at $T_{j-1},h$ has error $O(d(T_j)+\log j)$ eventually by a union bound. The centered fresh offsets are $O(j^{\gamma/2+1/4})$ eventually since the probability of an exceedance is $O_p(j^{\gamma-p/4})$ by the moment bound for any even $p>4(\gamma+1)$. The drift errors are $O(d(T_j))$. The same Brownian oscillation bound covers these offsets. Equation~\eqref{eq:ball} transfers the result to integer ball scales almost surely with error $O(d(t)+\log(2+t))$. Monotonicity between consecutive integers and Brownian oscillation extend it to all real times. As $(\gamma/2+1/4)/(\gamma+1)=(2+\alpha)/5$, this proves \eqref{eq:asip}, taking countably many $\eta\downarrow0$. It also proves exact dimension $D$ and a Gaussian limit of variance $v$ at scale $\sqrt t$, allowing $v=0$. By \eqref{eq:ball} and the mean estimate, the same Gaussian limit holds for $X_t/\sqrt t$ and $(I_t-Dt)/\sqrt t$. If $D=s$, counting gives $\Pr(I_t>Dt+L d(t)+x)\le e^{-x}$ for suitable $L$. Since $d(t)=o(\sqrt t)$ the Gaussian limit forces $v=0$. Under bounded packing $D<s$ implies $v>0$ by Theorem~\ref{th:dep}, since otherwise the ball variance would stay bounded.

\subsection{The expansion at one}

Write $K_t(z)=\log\E\exp(zX_t/\sqrt t)$. The centered error $\Delta$ for equal halves has $\E\exp(c|\Delta|/d(t))$ uniformly bounded for small $c>0$ by \eqref{eq:join}. Hence $\log\E e^{w\Delta}\lesssim w^2d(t)^2$ for $|w|d(t)\le c/2$ by centering and Taylor's inequality. Choose $0<\kappa<1/2-\alpha$ and conjugate $p=1+t^{-\kappa}$, $p'=1+t^\kappa$. For sufficiently large $t$ and small $|z|$, H\"older and independence give
\[
 K_t(z)\le(2/p) K_{t/2}(pz/\sqrt2)+L p' z^2d(t)^2/t.
\]
Here $p'|z|d(t)/\sqrt t$ stays small. After division by $z^2$, the inherited coefficient is $p$. Down the halving chain until a large fixed threshold, $p/\sqrt2<1$, the product of the $p$'s stays bounded and $\sum p'd(t)^2/t$ along the chain is uniformly bounded since $\kappa+2\alpha<1$. The initial compact range gives a uniform quadratic bound by boundedness and centering. Thus $K_t(z)\lesssim z^2$ near zero uniformly for $t\ge1$. On a smaller interval this gives uniform integrability of the exponentials, so the Gaussian limit implies $K_t(z)\to vz^2/2$ there.

In \eqref{eq:Ferror} the independent case has no $q\log C$ term. Therefore
\[
 K_t(z)=t[P(1-z/\sqrt t)-Dz/\sqrt t]+O(|z|d(t)/\sqrt t).
\]
Take fixed small nonzero $z$ of the sign of $h$ and $t=z^2/h^2$. This proves \eqref{eq:expansion} and $D=-P'(1)$. With bounded packing the differentiability on an open interval established in Section~\ref{sec:q} gives $P''(1)=v$ by convex secants. For growing packing \eqref{eq:expansion} asserts a quadratic expansion at one. We leave positivity for a dimension deficit under polynomial packing open.

\subsection{Moderate deviations and the spectrum}

\begin{corollary}\label{co:moderate}
Under Theorem~\ref{th:iid}, if $b_t/\sqrt t\to\infty$ and $b_t/t\to0$, $(J_t-Dt)/b_t$ satisfies a large deviation principle of speed $b_t^2/t$ with rate $x^2/(2v)$ when $v>0$, and rate zero at zero and infinite elsewhere when $v=0$. For $v>0$, as $u\to0$ from either side,
\[
 \dim_H\{x\in K_0:\lim_{r\downarrow0}\log\nu(B(x,r))/\log r=D+u\}
 =D+u-\frac{u^2}{2v}+o(u^2),
\]
and all sufficiently close levels are attained.
\end{corollary}
\begin{proof}
For $I_t$ the scaled log transform at $\theta$ is
\[
 \frac{t}{b_t^2}\big[F_t(1-\theta b_t/t)-\theta b_t D\big]\longrightarrow v\theta^2/2
\]
by \eqref{eq:expansion}, \eqref{eq:Ferror} and $d(t)=o(b_t)$. The differentiable, everywhere finite limit gives the assertion by the G\"artner--Ellis theorem for $v>0$. For $v=0$ Chernoff at arbitrarily large fixed arguments gives superexponential tails outside each neighborhood of zero. The probability of $|J_t-I_t|>\delta b_t$ for fixed $\delta>0$ is superexponentially small on this speed by \eqref{eq:ball}.

For the level sets we use Feng's exact formalism \cite[Theorem~1.3, Proposition~3.1 and Definition~3.2]{Feng}. For a nonsingleton attractor his diameter cut is $t=n\log 2+\log\diam K_0$ at large $n$. Each dyadic cube then fits in a ball of radius $Ae^{-t}$ for fixed $A$, so \eqref{eq:packing} gives Feng's asymptotically weak separation condition, counting distinct maps. His Proposition~3.1 identifies his concave spectrum $\tau_\nu(q)$ with $-P(q)$ for $q>0$. His closed-ball definition of local dimension agrees with ours by bracketing radii $r/2,r,2r$. For a singleton $v=0$ by constant ball information.

For $v>0$ and small fixed $\delta>0$, the left and right secant slopes of $\tau_\nu$ from $1$ over length $\delta$ are $D+v\delta/2+o(\delta)$ and $D-v\delta/2+o(\delta)$, respectively. Hence for all sufficiently small $|u|$ the value $D+u$ lies strictly between the limiting slopes at $+\infty$ and $0+$. Feng's Theorem~1.3 gives attainment and the dimension as the infimum of $q(D+u)-\tau_\nu(q)$ over \emph{real} $q$. By concavity, outside $(1-\delta,1+\delta)$ this expression exceeds its value at $1$ for these $u$. Thus only positive orders enter, and every minimizer tends to one as $u\to0$. With $q=1-h$ the expression is
$D+u-hu+vh^2/2+o(h^2)$. Comparing with $h=0$ forces $|h|=O(|u|)$ at a minimum. Completing the square and testing $h=u/v$ proves the expansion.
\end{proof}

\section{When curvature transfers, and where the argument stops}\label{sec:examples}

\subsection{Distinct words at the stopping scale}

\begin{proposition}\label{pr:clock}
Assume bounded packing and \eqref{eq:qb}. Suppose distinct stopped words at each $t$ determine distinct maps. Let $\bar L$ and $\bar I$ be the mean rates per letter of $L$ and word information $I(w)=-\log\mu[w]$ under the comparable stationary law. Put $d_*=\bar I/\bar L$ and $X=I-d_*L$. Then
\[
 D=d_*,\qquad P''(1)=v_X/\bar L ,
\]
where $v_X$ is the variance limit per letter in Theorem~\ref{th:symbol} for $X$. In particular $P''(1)>0$ if $D<s$.
\end{proposition}
\begin{proof}
Define
\[
 Q(h,r)=\lim_n n^{-1}\log\E_\mu\exp\{hX(x_1\cdots x_n)-rL(x_1\cdots x_n)\}.
\]
It exists by \eqref{eq:partition}, is finite convex and has secant slopes in $r$ between $-b$ and $-a$. There is a unique root $r(h)$ in that variable. At the root the weights
$\mu[w]^{1-h}e^{-(hd_*+r(h))L(w)}$
have level sums bounded above and below by positive constants. Their concatenation ratios are likewise bounded for fixed $h$. Extend every stopped word to a common longer level and use these bounds on the sums over extensions. This gives the same two bounds on the stopping partition. Since $L(w)=t+O(1)$ there, injectivity and \eqref{eq:Ferror} give $P(1-h)=hd_*+r(h)$ for $h<1$.

By Theorem~\ref{th:symbol}, $Q(h,0)=v_X h^2/2+o(h^2)$, so $r(h)=O(h^2)$. For nonzero roots the secant in $r$ from zero to $r(h)$ tends to $-\bar L$. Indeed bracket it by secants on adjacent intervals of fixed small length, pass to $h=0$ by continuity, then shrink the intervals using differentiability of $Q(0,\cdot)$ at zero. Thus $r(h)=v_X h^2/(2\bar L)+o(h^2)$, also along any vanishing roots. Section~\ref{sec:q} and convex secants prove the identities. If $v_X=0$, $X$ is bounded and the root is identically zero. Taking $h=1$ in the stopped-weight estimate gives $s=d_*$. This proves the last assertion.
\end{proof}

A letterwise factor preserves \eqref{eq:qb} by summing over preimages. Thus duplicate letters may first be merged if the resulting system meets the proposition's assumptions.

\subsection{A projection with a large joining error}

On $[0,1]$ take
\[
 \phi_i(x)=x/2+i/4\quad (i=0,1,2),\qquad \phi_3(x)=x/4 .
\]
The attractor is the full interval. There are exact overlaps $\phi_{02}=\phi_{10}$ and $\phi_3=\phi_{00}$ (Figure~\ref{fig:intervals}). At ratio $2^{-k}$ translations are on the grid $2^{-k-1}\mathbb Z$ by composition, and a stop uses at most two consecutive $k$. This proves bounded packing.

\begin{figure}[!hb]
 \centering\input{figures/intervals.tex}
 \caption{Images of the unit interval under the four generators and two pairs of equal maps. Each bottom row represents one map with two different words. The shorter generator $\phi_3$ reaches scale $1/4$ in a single letter.}
 \label{fig:intervals}
\end{figure}

Use a stationary Markov chain with transition matrix $P_{ij}$ having diagonal $(0.90,0.99,0.90,0.90)$ and the remaining probability in each row equally divided among the other letters. All entries are positive, so \eqref{eq:qb} follows by bounding $P_{ij}/\pi_j$ with $\pi$ the stationary distribution. The entropy per letter is at most $-0.9\log 0.9-0.1\log(0.1/3)<\log2$. By the ergodic theorem the negative log mass of a typical word divided by its length tends to that entropy. The image of an $n$-word fits in a ball of radius $2^{1-n}$ centered at its sampled point. Thus $D<1$ and the second case of Theorem~\ref{th:dep} applies.

Take $r=\log2$, $t=m\log2$, $m\ge2$, and the word $10^m$. Its terminal map also has representation $0\,1^{m-1}2$, both having translation $1/4$ and ratio $2^{-(m+1)}$. Its mass is at least $\pi_0P_{01}(0.99)^{m-2}P_{12}$. The product of the two stopped map masses is at most $\pi_1(0.90+0.1/3)^{\lceil m/2\rceil-1}$. Indeed, each word representing the zero translation at time $t$ uses only $0$ and $3$ and has length at least $\lceil m/2\rceil$. The union of all its representing cylinders is therefore contained in the event that the first $\lceil m/2\rceil$ letters lie in $\{0,3\}$. As $0.99>\sqrt{0.90+0.1/3}$ the ratio diverges. The error in \eqref{eq:join} is unbounded below even after linear centering. This defeats the pointwise hypothesis used to remove a gap in Section~\ref{sec:split}. It leaves the existence of curvature open for general dependent overlaps.

The projected dyadic law also fails \eqref{eq:qb}. A point below $2^{-m}$ requires at least $\lfloor m/2\rfloor-1$ initial letters in $\{0,3\}$ since any other letter adds a translation at least $1/4$ times the previous contraction. Its probability is $O((0.90+0.1/3)^{m/2})$. Yet the dyadic cylinder $10^m$ has mass at least $c(0.99)^m$, since $\phi_1^m$ maps the open right half into it and a fixed further prefix $220$ forces an interior right-half point. There are no atoms by positive exact dimension. Nor can this measure come from independent identically distributed letters on the same four maps. Mass within $2^{-m}$ of one is at least $c(0.90)^m$ by the all-$2$ prefix and requires at least $m-2$ initial letters $2$. Hence an independent representation would have $p_2\ge0.90$. The all-$0$ prefix gives the same lower mass near zero, requiring $p_0+p_3\ge0.81$ by the left-end bound, a contradiction.

\subsection{Reciprocal Pisot parameters}

Let $\beta\in(1,2)$ be a Pisot number and take $\phi_i(x)=x/\beta+i$, $i=0,1$, with independent probabilities $1-p,p$, $0<p<1$. The attractor is an interval. For the classical symmetric convolution, Feng \cite[\S1, pp.~3--4]{Feng} reviews the earlier positive-order differentiability results. The second derivative and its sign here come from Theorem~\ref{th:iid}. Distinct level-$n$ translations are separated by at least $c\beta^{-n}$, since multiplying a difference by $\beta^{n-1}$ gives a nonzero algebraic integer whose other conjugates are uniformly bounded by geometric series. Its norm is a nonzero integer. Thus packing is bounded and $s=1$.

For clarity we give the dimension-deficit argument. Along frequencies $2\pi\beta^k$ the Fourier modulus tends to
$\prod_{j\in\mathbb Z}|1-p+p e^{2\pi i\beta^j}|>0$.
Both tails approach one exponentially, using the integral trace and contracting conjugates for positive powers. No power belongs to $\mathbb Z+1/2$. A positive power is an algebraic integer and a negative power equal to $1/2$ would force a positive power equal to two, impossible at the other conjugates. This is the nondecay argument of Erd\H{o}s, here with arbitrary positive weights. For the classical singularity result at equal weights see \cite[\S1]{Feng}.

If $D=1$, then $\log N_t-H_t=O(1)$ at $t=n\log\beta$ by \eqref{eq:Ferror} and $H_t=Dt+O(1)$ from Section~\ref{sec:independent}. This difference is the relative entropy of the translation law against the uniform law on distinct translations. The former converges weakly to $\nu$, while every subsequential limit of the latter has bounded density by separation and $N_t\asymp e^t$. Lower semicontinuity of relative entropy in both arguments (equivalently its variational formula over bounded continuous tests) gives absolute continuity of $\nu$, contradicting nondecay by the Riemann--Lebesgue lemma. Thus $D<1$. Theorems~\ref{th:dep} and \ref{th:iid} and Corollary~\ref{co:moderate} give positive classical curvature and the two-sided local spectrum expansion at every such bias.

\appendix
\section{A quasi-Bernoulli source without dyadically summable mixing}\label{sec:mixing}

The absence of a mixing rate in Theorem~\ref{th:symbol} matters even on eight letters. Write $\alpha(n)$ for the supremum of absolute covariances of event indicators from the past through site zero and the future from site $n$, and $\rho(n)$ for the supremum of absolute correlations of nonconstant square-integrable functions of these two blocks. We give a stationary full-support example with $\sum_{j\ge1}\rho(2^j)=\infty$. For comparison, dyadic summability of $\rho$ is a sufficient condition in the martingale approximation result of Gordin and Peligrad \cite[Proposition~7]{GP} for additive sums.

Take independent streams of independent fair signs $(A_i),(B_i)$, $i\in\mathbb Z$. For $k\ge1$ let $N_k=2^{2^k}$, $m_k=2^k$ and $c_k=2^{-k-1}$. At a fixed scale write $N=N_k$ and $m=m_k$. Let $J_{k,i}$ indicate that the pattern $+$ followed by $m$ minus signs ends in the $B$ stream at $i$ and has no end among the preceding $N$ sites. An end has probability $1/(2N)$. Given an end, overlapping earlier ends are impossible and disjoint earlier patterns retain their ordinary probabilities. Thus $\Pr(J_{k,i}=1)\ge1/(4N)$ by a union bound. These selected ends are more than $N$ apart.

Given the two streams, draw independent signs $C_i$ with conditional means
\[
 \sum_{k\ge1} c_k J_{k,i} S_{k,i},\qquad
 S_{k,i}=\operatorname{sign}\Big(\sum_{j=i-7N_k+1}^{i-6N_k}A_j\Big),
 \qquad\operatorname{sign}(0)=0.
\]
The means are at most $1/2$ in absolute value. This construction is stationary with full support. Compare the likelihood of any future triple word given two different pasts. The future input signs are fresh, since past outputs depend only on past inputs and independent auxiliary randomness. With the future inputs fixed, a term of scale $k$ can change only at sites $1,\ldots,7N_k$, on the union of the two sets of selected ends there, of size at most $14$. Each difference in conditional means costs at most $2c_k$ for that term. The log likelihood of either output sign is $2$-Lipschitz in the mean on $[-1/2,1/2]$. The total absolute log likelihood difference is therefore at most $56\sum_k c_k$. Averaging over pasts proves \eqref{eq:qb} for the triple process.

For fixed $k$ put
\[
 Y=\sum_{3N\le i<4N} J_{k,i}C_i,\qquad
 Z=(4N)^{-1/2}\sum_{j=-4N+1}^0 A_j .
\]
Then $|Y|\le1$ and $Y$ uses only sites from $N$ onwards, since detecting the earliest selected end needs inputs only from $2N-m\ge N$. We have $\E Z=0$ and $\E Z^2=1$. Each matching $N$-term sum defining $S_{k,i}$ lies inside the past block of $Z$, so
$\E[ZS_{k,i}]=\E|\sum_{j=1}^N A_j|/\sqrt{4N}$ is bounded below by a positive constant by the central limit theorem and uniform integrability. This lower bound persists, with a smaller constant, if we clip $Z$ to $[-M,M]$ for a large fixed $M$, since $\E|Z|\1_{\{|Z|>M\}}\le1/M$. Call the clipped variable $Z_M$. For every other scale $\E[Z_M S_{l,i}]\ge0$ by association of independent signs, or by iterating the one-variable covariance inequality for increasing functions. Independence of $A$ and $B$ then gives
\[
 \E[Z_M Y]\ge c_k\sum_{3N\le i<4N}\Pr(J_{k,i}=1)\E[Z_M S_{k,i}]\gtrsim c_k .
\]
By symmetry $\E Z_M=0$. Integrating the level-set indicators of the bounded variables gives $|\operatorname{Cov}(Z_M,Y)|\le4M\alpha(N_k)$, and $\alpha(n)\le\rho(n)/4$ by the variance bound for indicators. Therefore $\alpha(N_k)\gtrsim c_k$ and even $\alpha$ has no polynomial upper bound. By monotonicity, each range $2^{k-1}<j\le2^k$ contributes at least a fixed positive amount to the dyadic sum for $\rho$.

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems and oversaw the work. AI systems contributed substantially to mathematical derivations, literature analysis, criticism of the arguments, figures and manuscript preparation. The results are presented with written proofs.

\begingroup
\raggedright
\bibliographystyle{unsrtnat}
\bibliography{curvature}
\endgroup
\end{document}

%% file: figures/split.tex
\begin{tikzpicture}[x=1.21cm,y=.72cm,font=\small,>=Stealth]
 \fill[rust!9] (5,-.32) rectangle (7,3.53);
 \foreach \j in {0,1,2,3}{
  \draw[ink!23,line width=.35pt] (-.12,\j)--(10.15,\j);
  \node[anchor=east,text=ink] at (-.16,\j) {$\j$};}
 \node[text=ink] at (-.4,3.65) {$S_i$};
 \draw[ink,dashed] (5,0)--(5,3);
 \draw[ink,line width=1.1pt] (0,0)--(1,1)--(2,2)--(3,1)--(4,2)--(5,3);
 \draw[rust,line width=1.1pt] (5,3)--(6,2)--(7,1);
 \draw[aqua,line width=1.1pt] (7,1)--(8,2)--(9,1)--(10,0);
 \foreach \i/\j in {0/0,1/1,2/2,3/1,4/2,5/3,6/2,7/1,8/2,9/1,10/0}{
  \fill[ink] (\i,\j) circle (1.8pt);
  \node at (\i,-.5) {$\i$};}
 \node at (10.45,-.5) {$i$};
 \draw[draw=rust,fill=white,thick] (7,1) circle (3pt);
 \draw[<- ,ink,thick] (.5,3.7)--(4.65,3.7) node[midway,above] {Left half, read backwards};
 \draw[->,aqua,thick] (5.35,3.7)--(9.5,3.7) node[midway,above] {Right half, sign reversed};
 \node at (5,3.75) {$k$};
 \node[rust] at (6,.45) {$g=2$};
\end{tikzpicture}

%% file: figures/intervals.tex
\begin{tikzpicture}[x=2.51cm,y=.5cm,font=\small]
 \foreach \x/\v in {0/0,1/{1/4},2/{1/2},3/{3/4},4/1}{
  \draw[ink!24,dashed] (\x,.55)--(\x,6.45);
  \node[text=ink] at (\x,7) {$\v$};}
 \foreach \y/\l/\r/\lab/\col in {6/0/2/{\phi_0}/ink,5/1/3/{\phi_1}/ink,4/2/4/{\phi_2}/ink,3/0/1/{\phi_3}/ink,2/1/2/{\phi_{02}=\phi_{10}}/aqua,1/0/1/{\phi_3=\phi_{00}}/rust}{
  \node[anchor=east,text=\col] at (-.13,\y) {$\lab$};
  \draw[\col,line width=2.1pt] (\l,\y)--(\r,\y);
  \fill[\col] (\l,\y) circle (2pt) (\r,\y) circle (2pt);}
\end{tikzpicture}